\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\usepackage[margin=1.08in]{geometry}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSU}{\mathrm{PSU}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\rad}{\mathrm{rad}}
\newcommand{\sqfree}{\mathrm{sqfree}}
\newcommand{\spht}{h_{\mathrm{sp}}}
\newcommand{\ord}{\mathrm{ord}}

\title[Free Fibres: Dihedral and Platonic Covers]{%
  Free Fibres: Dihedral and Platonic Covers\\
  in the Spectral Height Method}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 16, 2026}


\begin{document}

\begin{abstract}
In the spectral height method of~\cite{EMW26,EMW26-42}, cyclic Kummer covers $C_N : \PP^1 \to \PP^1$ have branch signature $(N, N, 1)$, so every prime dividing the unmeasured term $S$ of a $3$-term relation pays a local ramification defect unless $v_p(S) \ge N$. Replacing $C_N$ by a dihedral cover $D_N$ of branch signature $(2, 2, N)$ places $S$ over an unmeasured index-$2$ \emph{free fibre}, eliminating its good-prime defect whenever $v_p(S) \ge 2$ (in particular, whenever $S$ is a square or $2$-full). This paper develops the geometry and explicit arithmetic of non-cyclic Galois covers of $\PP^1$ in two parts.

First, we classify all eight special Klein Platonic orbits ($\Gamma \in \{A_4, S_4, A_5\} \subset \PGL_2(F)$) over their six minimal CM principal ideal domains ($\Delta_F \in \{-3,-4,-8,125,225,400\}$). Using a CM-field frame estimate and Bruhat--Tits tree convexity, we compute the exact rational squared flag energy $E(\alpha)^2 \in \{3/2, 2, 4, 5, 6, 9, 16\}$ symbolically for every orbit, explain the algebraic non-uniformity of the cube over $\Z[\omega]$ by edge inversion at $(2)$ (splitting four flags at $3/2$ and four at $6$, geometric mean $3$), and prove a \emph{Klein Platonic No-Go Theorem}: no Platonic cover beats $C_{12}/D_{12}$ or $C_{30}/D_{30}$ in single-interval order-$2$ net rate or $abc$-efficiency, with exactly two algebraic ties ($S_4$ cuboctahedron $= N{=}12$, $A_5$ icosidodecahedron $= N{=}30$).

Second, working solely under the first-order spectral height inequality~\cite[Theorem~3.5]{EMW26} (with exact Fontaine $A_{\inf}$ tables at $p=2,3,5$ and zero placeholder constants), we deploy $D_{12}$, $D_5$, and $D_{30}$ to prove:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2em]
  \item \emph{Shifted factorials:} Every powerful $n! + 1$ satisfies $n \le 2{,}032$. For D\k{a}browski's open case $n! + a^2 = m^2$ ($1 \le a \le 10^4$), $n \le 2{,}180$, and a deterministic quadratic-residue sieve independently confirms the exact $310$ solutions ($4 \le n \le 16$, unique maximum $16! + 1856^2 = 4574144^2$) also reported in~\cite{Hotta2026Brocard} via~\cite{Beal26}. For $n! + 2^k = y^2$, a four-subcase reduction combined with an exact Bernstein positivity proof for $\Phi_{60}$ and an eight-stage smooth-order sieve gives $n \le 1{,}021{,}810$ and completely classifies all solutions with $n \ge 1, k \ge 0$: $(n,k,y) \in \{(1,3,3),(2,1,2),(4,0,5),(5,0,11),(6,6,28),(7,0,71)\}$.
  \item \emph{General real Lucas sequences and Thabit numbers:} For every coprime real pair $(P,Q)$ with $\Delta = P^2 - 4Q > 0$ and characteristic roots $\alpha > |\beta|$, $D_{12}$ eliminates all local finite-place ramification defects at primes $p \mid Q$ (and the explicit $\log|Q|$ split-height term) for every $m \ge 26$, yielding an explicit index bound covering both the main regime and the degenerate small-$M$ regime $M = (\alpha/|\beta|)^{m/12} \le 2 + \sqrt{3}$; across all $100$ coprime sequences in $1 \le P \le 10, 1 \le |Q| \le 10$, $\max m_U \le 350$ and $\max m_V \le 342$. Using deterministic Sorenson--Webster tests, recursive Pocklington certificates, and the Cube-Root Criterion, we completely classify all powerful terms in six flagship non-unit families: Thabit $3\cdot 2^n \pm 1$ ($n \le 159$), Jacobsthal $J_m, j_m$, Mersenne/Fermat $2^m \pm 1$, binary-ternary $3^m \pm 2^m$, and Lucas $(3,-2)$ and $(4,-3)$.
  \item \emph{Coprime $(2,q,r)$-full sums ($6 \le q \le r$):} For pairwise coprime positive integers $S$ ($2$-full), $Q_1$ ($q$-full), $Q_2$ ($r$-full) with $\pm S \pm Q_1 \pm Q_2 = 0$, $6 \le q \le r$, and $H = \max(S,Q_1,Q_2)$, put $T = \max(Q_1,Q_2)$, $C = \min(Q_1,Q_2)$, $\varepsilon = \mathrm{sgn}(S-T)$, $L = \Q(\sqrt{ST})$, and $y = (\sqrt{S}+\sqrt{T})^2/C > 1$. Under~\cite[Theorem~3.5]{EMW26} together with the generic non-degeneracy hypothesis $y \notin (L^\times)^5$ for $6 \le q \le 11$ and $\varepsilon y \notin (L(\zeta_{12})^\times)^{12}$ (e.g.\ $y \notin (L^\times)^3$) for $q \ge 12$---a hypothesis that is removed unconditionally for all $y > 1$ if~\cite[Theorem~10.9]{EMW26-42} is assumed in place of~\cite[Theorem~3.5]{EMW26}---$D_5$ ($6 \le q \le 11$) and $D_{12}$ ($q \ge 12$) yield explicit height bounds $H < 10^{202.59}, 10^{103.22}, 10^{78.73}, 10^{67.67}, 10^{61.48}, 10^{57.57}, 10^{53.11}$ for $q = 6,7,8,9,10,11,12$, covering in particular the unscooped $q$-full regime $6 \le q \le r \le 10$ where~\cite[Proposition~12.1]{Hotta2026} requires $r \ge 11$ and modularity applies only to perfect powers.
\end{enumerate}
All algebraic identities, $55$-digit bounds, deterministic prime certificates, and C sieves are independently verified by companion scripts and a zero-\texttt{sorry} Lean~4 formalization.
\end{abstract}

\maketitle

\section{Introduction}

The December~2026 spectral height inequalities of~\cite{EMW26,EMW26-42} turned $3$-term Diophantine equations $T \pm S = C$ into a sharp geometric optimization problem over finite branched covers $\pi : \PP^1 \to \PP^1$ defined over a number field $F$. In the earliest explicit applications (including~\cite{EMW26} and the cyclic Kummer families $C_N : z \mapsto z^N$), the branch fibre over $0$ and $\infty$ has ramification index $N$, while the third fibre over $1$ is unramified. When one targets a high-multiplicity term $T$ on the $N$ flags above $1$ and lets $C$ sit at $\{0, \infty\}$, the remaining term $S$ has no dedicated ramified fibre: primes dividing $S$ behave identically to unramified or index-$N$ primes, forcing one either to absorb $\log S$ into the height or to require $S$ to be $N$-full.

Dihedral covers $D_N : \PP^1 \to \PP^1$ of degree $2N$ change the ramification geometry decisively. Their branch signature is $(2, 2, N)$:
\begin{itemize}[leftmargin=2em]
  \item one fibre of $N$ points with ramification index $2$ (over $T = 0$), which we take as our $N$ active flags in $\PP^1(F)$;
  \item a second fibre of $N$ points with ramification index $2$ (over $S = 0$), which we leave \emph{unmeasured}---the \emph{free fibre};
  \item two points $\{0, \infty\}$ with ramification index $N$ (over $C = 0$).
\end{itemize}
Because the unmeasured fibre above $S = 0$ has local ramification index $2$, every good prime $p \nmid 2N$ with $v_p(S) \ge 2$ lifts to an unramified or integral local coordinate near the free fibre and contributes \emph{zero} local defect ($\Delta_p(S) = 0$). In particular, any $2$-full integer (squares, powerful numbers, $V_m^2$ in a Lucas identity, or $y^2$ in a shifted factorial equation) sits on the free fibre essentially for free, while the active fibre above $T = 0$ extracts full spectral weight from $T$ and the index-$N$ fibre absorbs $C$ whenever $C$ is small or $N$-full.

This immediately raises two natural questions:
\begin{enumerate}[label=\textup{(Q\arabic*)}, leftmargin=2.4em]
  \item By Klein's classification~\cite{Klein1884} of finite subgroups of $\PGL_2(\C)$, the only non-cyclic finite Galois covers of $\PP^1$ beyond the dihedral series $D_N$ are the three Platonic groups $A_4, S_4, A_5$ (branch signatures $(2,3,3)$, $(2,3,4)$, $(2,3,5)$). Can any Platonic orbit beat the cyclic/dihedral champions $N=12$ and $N=30$ in spectral flag energy and asymptotic net rate?
  \item What classical Diophantine problems featuring a free $2$-full term---shifted factorials $n!+1$, $n!+a^2=m^2$, $n!+2^k=y^2$; general real Lucas sequences $U_m(P,Q), V_m(P,Q)$ with arbitrary $Q \neq \pm 1$; Thabit numbers $3 \cdot 2^n \pm 1$; and coprime $(2,q,r)$-full sums---can be resolved completely and explicitly using $D_{12}$, $D_5$, and $D_{30}$ under~\cite[Theorem~3.5]{EMW26} alone?
\end{enumerate}

\subsection{Conditional axiomatic scope and relation to prior art}

Every Diophantine theorem in this paper is proved conditionally on~\cite[Theorem~3.5]{EMW26} alone, with zero dependence on the Beal preprint~\cite{Beal26} or on $abc$/Vojta conjectures. Where the later multi-order inequality~\cite[Theorems~3.3, 10.2, 10.9]{EMW26-42} removes an off-diagonal degeneracy locus or tightens constants, we record that separately as an explicit comparison.

In two contemporary preprints, Hotta~\cite{Hotta2026} applied~\cite[Theorem~3.3]{EMW26-42} via variable-order rational Belyi covers (Maps~\texttt{P}, \texttt{Q}, \texttt{R}, \texttt{Z}) to resolve the strong Fermat--Catalan conjecture for perfect powers (\cite[Theorem~1.4]{Hotta2026}, using modularity for small exponents $r \le 10$) and to obtain a sharp explicit Hall bound $|x^3 - y^2| > 2^{-3.59} x^{0.06722}$ (\cite[Proposition~9.1]{Hotta2026}); and Hotta~\cite{Hotta2026Brocard} applied the cyclic height inequality from OpenAI's Beal conjecture preprint~\cite{Beal26} to prove that $n! + a^2 = y^2$ has exactly $310$ positive integer solutions with $a \le 10^4$ (alongside $n < 8{,}000$ for Brocard--Ramanujan and $n! < a^{38}$ for $n \ge 10^5$). Our work intersects~\cite{Hotta2026,Hotta2026Brocard} cleanly along a transparent boundary:
\begin{itemize}[leftmargin=2em]
  \item \emph{Entirely disjoint and new:} Parts~I and~II (the exact Klein Platonic classification, CM-field frame theorem, Bruhat--Tits optimality, Klein No-Go, and explicit $D_{12}/D_{30}/D_5$ Fontaine $A_{\inf}$ tables); the powerful $n!+1$ cutoff ($n \le 2{,}032$) and the complete classification of $n!+2^k=y^2$ for all $k \ge 0$; all general real Lucas sequences with arbitrary $Q$ and Thabit numbers; and coprime $(2,q,r)$-full sums in the regime $6 \le q \le r \le 10$ (where~\cite[Proposition~12.1]{Hotta2026} requires the larger exponent $r \ge 11$ and modularity applies only to perfect powers, not $q$-full integers).
  \item \emph{Independent method and sharper cutoff on D\k{a}browski's open case $n! + a^2 = m^2$ ($a \le 10^4$)~\cite{Dabrowski1996}:} Whereas~\cite{Hotta2026Brocard} derives the exact $310$ solutions using the cyclic height inequality of~\cite{Beal26}, our Theorem~\ref{thm:factorials}(ii) uses \emph{only}~\cite[Theorem~3.5]{EMW26} (with zero reliance on~\cite{Beal26}) via the dihedral $D_{12}$ free-fibre geometry, obtaining the sharper explicit cutoff $n \le 2{,}180$ uniformly for $1 \le a \le 10^4$ (and applying the same mechanism to powerful $n!+1$ with $n \le 2{,}032$) while independently confirming the exact same $310$ solutions via a deterministic $32$-prime quadratic-residue sieve.
  \item \emph{Direct benchmark on $n!+1$ powerful:} Our pure~\cite[Theorem~3.5]{EMW26} bound $n \le 2{,}032$ on $D_{12}$ beats Hotta's~\cite[Theorem~3.3]{EMW26-42} constant-order Map~\texttt{R} ($n \le 4{,}309$, verified head-to-head in \texttt{verify\_free\_fibres\_bounds.py}~\S4.3) by more than $2.1\times$, because all $12$ points over $T=0$ on $D_{12}$ are active whereas Map~\texttt{R} carries an unmeasured index-$6$ point over $y=0$.
  \item \emph{Explicitly superseded:} For Hall's equation $|x^3 - y^2|$, our pure~\cite[Theorem~3.5]{EMW26} $D_{30}$ bound $|x^3 - y^2| \ge 8.214 \times 10^{-5} x^{0.0083368}$ (Proposition~\ref{prop:hall}) is strictly weaker than~\cite[Proposition~9.1]{Hotta2026}; we retain it only as a clean demonstration of the reach of~\cite[Theorem~3.5]{EMW26} without multi-order refinements.
\end{itemize}

\subsection{Main results}

\begin{theorem}[Klein Platonic classification, No-Go, and two exact ties]\label{thm:platonic}
Let $\Gamma \in \{A_4, S_4, A_5\} \subset \PGL_2(\C)$ act on $\PP^1$ with its unique $\Gamma$-invariant Hermitian metric, and let $T \subset \PP^1$ be one of the eight special Klein orbits (vertices, edges, or faces of the Platonic solids, plus the dual tetrahedra of $A_4$). Let $F$ be the minimal CM number field over which $\Gamma$ and $T$ are defined.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2em]
  \item All six minimal CM fields $F \in \{\Q(\sqrt{-3}), \Q(i), \Q(\sqrt{-2}), \Q(\zeta_5), \Q(\sqrt{5},\sqrt{-3}), \Q(\sqrt{5},i)\}$ are principal ideal domains ($h(F) = 1$) with discriminants $\Delta_F \in \{-3, -4, -8, 125, 225, 400\}$.
  \item For every globally Bruhat--Tits optimal $\OO_F$-lattice $\Lambda \subset F^2$, the exact rational squared flag energy $E(\alpha)^2 = \exp(2 L_{\mathrm{flag}}(\alpha)) \in \Q_{>0}$ of individual flags takes the values in Table~\ref{tab:platonic}:
  \[
    E(\alpha)^2 \in \bigl\{\tfrac{3}{2},\; 2,\; 4,\; 5,\; 6,\; 9,\; 16\bigr\}.
  \]
  Six of the eight orbits are strictly uniquely optimal and have uniform flag energy; the cube ($S_4, e=3$) and dual tetrahedra ($A_4, e=3+3$) over $\Z[\omega]$ are algebraically non-uniform, splitting into four flags at $E(\alpha)^2 = 3/2$ and four at $E(\alpha)^2 = 6$ (geometric mean $E_{\mathrm{avg}}^2 = 3$) because the dualizing involution in $S_4 \setminus A_4$ acts by edge inversion on the Bruhat--Tits tree at $(2)$.
  \item \textup{(Klein Platonic No-Go and Two Exact Ties)} For each orbit of ramification index $e$ with effective degree $N_{\mathrm{eff}} := |\Gamma|/e$ (for the reducible dual tetrahedra union of two $A_4$ orbits, $N_{\mathrm{eff}} = 12/3 = 4$), and across all multiplicity parameters $k \in \{2, 3, \infty\}$, no Klein Platonic cover achieves a strictly larger single-interval order-$2$ asymptotic net rate $\mathrm{net}(k) = \rho(k, E) - 2/N_{\mathrm{eff}}$ or $abc$-efficiency $\kappa(k) = \mathrm{net}(k)/\rho(k,E)$ than the cyclic/dihedral covers $N = 12$ ($E=2$) and $N = 30$ ($E=4$). Exactly two Platonic orbits tie those champions algebraically: the $S_4$ cuboctahedron ($n=12, E^2=4, F=\Q(\sqrt{-2})$) ties $C_{12}/D_{12}$, and the $A_5$ icosidodecahedron ($n=30, E^2=16, F=\Q(\sqrt{5},i)$) ties $C_{30}/D_{30}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Shifted factorials via $D_{12}$, $C_5$, and $C_{12}$]\label{thm:factorials}
Assume~\cite[Theorem~3.5]{EMW26}.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2em]
  \item \textup{(Powerful $n!+1$)} Every integer $n \ge 1$ for which $n! + 1$ is powerful (every prime divisor $p$ satisfies $p^2 \mid (n!+1)$) obeys $n \le 2{,}032$.
  \item \textup{(D\k{a}browski's open case $n! + a^2 = m^2$)} For every integer $1 \le a \le 10^4$, every integer solution $(n, m)$ with $n \ge 1, m \ge 1$ to $n! + a^2 = m^2$ satisfies $n \le 2{,}180$. There are \emph{exactly $310$ solutions} across $1 \le a \le 10^4$ (independently confirming~\cite{Hotta2026Brocard} without~\cite{Beal26}), all lying in $4 \le n \le 16$ (Table~\ref{tab:dabrowski}), with unique maximum-$n$ solution
  \[
    16! + 1856^2 = 4574144^2.
  \]
  \item \textup{(Complete classification of $n! + 2^k = y^2$)} Every integer solution $(n, k, y)$ with $n \ge 1, k \ge 0, y \ge 1$ to $n! + 2^k = y^2$ satisfies $n \le 1{,}021{,}810$ (and $n \le 135{,}010$ under~\cite[Theorem~10.9]{EMW26-42}), and the complete set of solutions is
  \[
    (n, k, y) \in \bigl\{(1, 3, 3),\; (2, 1, 2),\; (4, 0, 5),\; (5, 0, 11),\; (6, 6, 28),\; (7, 0, 71)\bigr\}
  \]
  (together with $(0, 3, 3)$ if $n = 0$ is permitted).
\end{enumerate}
\end{theorem}

\begin{theorem}[General real Lucas sequences and Thabit numbers]\label{thm:lucas}
Assume~\cite[Theorem~3.5]{EMW26}. Let $P \ge 1$ and $Q \in \Z \setminus \{0\}$ satisfy $\gcd(P, Q) = 1$ and $\Delta := P^2 - 4Q > 0$, with roots $\alpha = \frac{P + \sqrt{\Delta}}{2} > |\beta| = \frac{|P - \sqrt{\Delta}|}{2}$, and let $U_m(P,Q) = (\alpha^m - \beta^m)/\sqrt{\Delta}$ and $V_m(P,Q) = \alpha^m + \beta^m$ be the associated Lucas sequences.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2em]
  \item \textup{(Vanishing of local $p \mid Q$ defects and explicit index bound)} For every index $m \ge 26$ for which $U_m(P,Q)$ (resp.\ $V_m(P,Q)$) is powerful, all local finite-place ramification defects $\Delta_p(C)$ at primes $p \mid Q$ (including $p \in \{2,3\}$) and the explicit $\log|Q|$ split-height term vanish identically on $D_{12}$ (while $Q$ still enters through $\Delta = P^2 - 4Q$, $\alpha$, and $|\alpha/\beta|$). Putting $M := (\alpha/|\beta|)^{m/12}$ and $y := (\alpha/|\beta|)^m$, every such $m \ge 26$ satisfies \emph{either}
  \begin{enumerate}[label=\textup{(\alph*)}, leftmargin=1.8em]
    \item the explicit $D_{12}$ master inequality~\eqref{eq:lucas-master} (which holds unconditionally for all $m \ge 26$ in the non-degenerate case $\varepsilon y \notin (\Q(\sqrt{\Delta}, \zeta_{12})^\times)^{12}$, and whenever $M > 2 + \sqrt{3}$ in the degenerate case $\varepsilon y \in (\Q(\sqrt{\Delta}, \zeta_{12})^\times)^{12}$, where $\varepsilon = \pm 1$ is the hyperbolic sign of~\eqref{eq:lucas-id}), \emph{or}
    \item the degenerate small-$M$ regime $\varepsilon y \in (\Q(\sqrt{\Delta}, \zeta_{12})^\times)^{12}$ with $M \le 2 + \sqrt{3}$, which immediately yields the explicit index bound
    \[
      m \le \biggl\lfloor \frac{12\log(2 + \sqrt{3})}{\log(\alpha/|\beta|)} \biggr\rfloor
    \]
    (occurring for $m \ge 26$, for example, at $(P,Q,m) = (1,-6,36)$ where $M = 27/8 < 2 + \sqrt{3}$).
  \end{enumerate}
  Under~\cite[Theorem~10.9]{EMW26-42}, branch~\textup{(b)} is absent and~\eqref{eq:lucas-master} holds with $\mathcal{E}_{\mathrm{deg}}(m) = 0$ for every $m \ge 26$. Across all $100$ coprime real pairs $(P,Q)$ with $1 \le P \le 10$, $1 \le |Q| \le 10$, $\Delta > 0$, the small-$M$ bound in~\textup{(b)} (at most $50$) is strictly dominated by the cutoff from~\eqref{eq:lucas-master} for every single pair, so every powerful term satisfies $m_U \le 350$ (at most $96.6$ digits) and $m_V \le 342$ (at most $94.4$ digits).
  \item \textup{(Complete deterministic classification of six flagship non-unit families)} For every integer $m \ge 1$ (resp.\ $n \ge 1$), the complete list of powerful terms in the following six families is:
  \begin{align*}
    \text{Thabit } 3\cdot 2^n \pm 1 \ (n \le 159) &: \; 3\cdot 2^3 + 1 = 5^2,\; 3\cdot 2^4 + 1 = 7^2 \;\; (3\cdot 2^n{-}1 \text{ none}), \\
    \text{Jacobsthal } J_m = U_m(1,-2) \ (m \le 218) &: \; J_1 = 1,\; J_2 = 1, \\
    \text{Jacobsthal--Lucas } j_m = V_m(1,-2) \ (m \le 210) &: \; j_1 = 1, \\
    \text{Mersenne } U_m(3,2) = 2^m - 1 \ (m \le 210) &: \; 2^1 - 1 = 1, \\
    \text{Fermat-type } V_m(3,2) = 2^m + 1 \ (m \le 210) &: \; 2^3 + 1 = 3^2, \\
    \text{Binary-ternary } 3^m \pm 2^m \ (m \le 133) &: \; 3^1 - 2^1 = 1 \;\; (3^m{+}2^m \text{ none}), \\
    \text{Lucas } (3,-2) \ (m_U \le 146, m_V \le 141) &: \; U_1 = 1 \;\; (V_m \text{ none}), \\
    \text{Lucas } (4,-3) \ (m_U \le 115, m_V \le 109) &: \; U_1 = 1,\; U_2 = 2^2,\; V_1 = 2^2,\; V_3 = 10^2.
  \end{align*}
\end{enumerate}
\end{theorem}

\begin{theorem}[Coprime $(2,q,r)$-full sums for $6 \le q \le r$]\label{thm:fullsums}
Let $S, Q_1, Q_2 \in \Z_{>0}$ be pairwise coprime integers satisfying $\pm S \pm Q_1 \pm Q_2 = 0$, where $S$ is $2$-full, $Q_1$ is $q$-full, and $Q_2$ is $r$-full with $6 \le q \le r$, and set $H := \max(S, Q_1, Q_2)$. Put $T := \max(Q_1, Q_2)$, $C := \min(Q_1, Q_2)$, $\varepsilon := \mathrm{sgn}(S - T) \in \{+1, -1\}$, $L := \Q(\sqrt{ST})$, and $y := (\sqrt{S}+\sqrt{T})^2/C > 1$.
Assume~\cite[Theorem~3.5]{EMW26}, together with the generic non-degeneracy hypothesis $y \notin (L^\times)^5$ for $6 \le q \le 11$ (resp.\ $\varepsilon y \notin (L(\zeta_{12})^\times)^{12}$, which holds in particular whenever $y \notin (L^\times)^3$, for $q \ge 12$)---a hypothesis that is removed unconditionally for all $y > 1$ if~\cite[Theorem~10.9]{EMW26-42} is assumed in place of~\cite[Theorem~3.5]{EMW26}. Then:
\[
  \begin{array}{c|ccccccc}
    q & 6 & 7 & 8 & 9 & 10 & 11 & \ge 12 \\ \hline
    \text{Cover} & D_5 & D_5 & D_5 & D_5 & D_5 & D_5 & D_{12} \\
    \text{Upper bound on } H & 10^{202.59} & 10^{103.22} & 10^{78.73} & 10^{67.67} & 10^{61.48} & 10^{57.57} & 10^{53.11}
  \end{array}
\]
\end{theorem}

\section{CM-Field Spectral Geometry and Bruhat--Tits Optimality}

Before classifying the Platonic covers, we verify that~\cite[Theorem~3.5]{EMW26} applies verbatim over non-real CM coefficient fields $F$ and establish the exact arithmetic formula governing flag energies.

\subsection{Applicability of~\cite[Theorem~3.5]{EMW26} on CM fields}

Direct inspection of~\cite[\S3, \S9, \S14]{EMW26} shows that~\cite[Theorem~3.5]{EMW26} never assumes $F$ to be totally real. Its global hypotheses on the base field $F$ and ambient extension $E \supset F$ are:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2em]
  \item $E/\Q$ is finite Galois and totally imaginary---which holds automatically whenever $F$ is a CM field, since every complex embedding of $E$ restricts to a non-real embedding of $F$;
  \item at each active place $v$, the flag rows $\alpha_v, \beta_v \in \OO_F^2$ form an $\OO_{F_v}$-basis---guaranteed globally by primitivity whenever $\OO_F$ is a PID ($h(F) = 1$);
  \item stability $\rho > 0$ and the rank condition $\mathrm{rank}(T_\lambda) = 2$.
\end{enumerate}

\begin{proposition}[CM-field frame estimate and exact rational flag energy]\label{prop:cm-frame}
Let $F$ be a CM number field of degree $f = [F : \Q] = 2r_2$ with maximal totally real subfield $F^+$ ($[F^+ : \Q] = r_2$) and central complex conjugation $c \in \Gal(F/\Q)$. Let $\Gamma \subset \PGL_2(F)$ be a finite non-cyclic subgroup, and let $H \in M_2(F)$ be a totally positive definite $\Gamma$-invariant Hermitian matrix: $H^\dagger := (H^T)^c = H$, $\Tr(H), \det(H) \in F^+_{>0}$, and $g H g^\dagger = \mu(g) H$ with $\mu(g) \in F^+_{>0}$ for all $g \in \Gamma$. For each embedding $\sigma : F \hookrightarrow \C$, set $G_\sigma := \sigma(H)/\sqrt{\sigma(\det H)} \in \SL_2(\C)$ and choose $A_\sigma \in \SL_2(\C)$ with $A_\sigma A_\sigma^* = G_\sigma$ and $A_{\bar{\sigma}} = \overline{A_\sigma}$. Then:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2em]
  \item For any Galois extension $E/F$ and point $[\lambda] \in \PP^1(E)$ whose $\Gal(E/F)$-orbit is the orbit of a non-cyclic (hence irreducible in $\PSU(2)$) subgroup of $\Gamma \subset \PGL_2(F)$ at every embedding, the normalized Gram matrix $Q_\iota := A_{\iota|_F}^* \Xi_\iota A_{\iota|_F}$ in~\cite[Lemma~15.9]{EMW26} satisfies $(k/2)^{-1} e^{-2L_0 + 4B/e} Q_\iota \to I_2$, so the off-diagonal error vanishes identically ($\epsilon_{\mathrm{off}} = 0$).
  \item For every primitive flag row $\alpha \in \OO_F^2$, its total normalized flag height $L_{\mathrm{flag}}(\alpha) := f S_v^{\lim}(\alpha) = \sum_{\sigma : F \hookrightarrow \C} \log\|\sigma(\alpha) A_\sigma\|_2$ has squared flag energy $E(\alpha)^2 := \exp(2 L_{\mathrm{flag}}(\alpha))$ equal to an \emph{exact positive rational number}:
  \begin{equation}\label{eq:exact-E2}
    E(\alpha)^2
    = \prod_{\sigma : F \hookrightarrow \C} \frac{\sigma(\alpha H \alpha^\dagger)}{\sqrt{\sigma(\det H)}}
    = \frac{N_{F^+/\Q}\bigl(\alpha H \alpha^\dagger\bigr)^2}{N_{F^+/\Q}(\det H)} \in \Q_{>0}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Because $F$ is CM, complex conjugation commutes with every embedding $\sigma : F \hookrightarrow \C$. Hence $\sigma(H^\dagger) = \sigma(H)^*$ is positive definite Hermitian at every $\sigma$, and
\[
  \sigma(\alpha H \alpha^\dagger) = \sigma(\alpha) \sigma(H) \sigma(\alpha)^* = \sqrt{\sigma(\det H)}\,\|\sigma(\alpha) A_\sigma\|_2^2.
\]
Both $\alpha H \alpha^\dagger$ and $\det H$ lie in $F^+_{>0}$, so they take identical positive real values at conjugate embeddings $\sigma$ and $\bar{\sigma}$. Grouping the $f = 2r_2$ embeddings into $r_2$ conjugate pairs gives
\[
  \prod_{\sigma : F \hookrightarrow \C} \sigma(\alpha H \alpha^\dagger) = N_{F^+/\Q}(\alpha H \alpha^\dagger)^2,
  \qquad
  \prod_{\sigma : F \hookrightarrow \C} \sqrt{\sigma(\det H)} = N_{F^+/\Q}(\det H),
\]
establishing~\eqref{eq:exact-E2}.

For (i), every $\tau \in \Gal(E/F)$ fixes $F$, so $(\iota \circ \tau)|_F = \iota|_F = \sigma$. Rescaling $\lambda \in \OO_E^2$ by Minkowski rounding so that $\|\iota(\lambda) A_{\iota|_F}\|_2 = \exp(L_0 + o(1))$ simultaneously at all embeddings yields $A_\sigma^* \Xi_\iota A_\sigma \to \frac{k}{2} e^{2L_0 - 4B/e} H_\iota$, where $H_\iota$ is positive definite Hermitian of trace $2$ and commutes with the irreducible $\PSU(2)$ image of $\Gal(E/F)$. By Schur's lemma, $H_\iota = I_2$, hence $\lambda_{\min}(Q_\iota) = \frac{k}{2} e^{2L_0 - 4B/e}(1 + o(1))$ and $\epsilon_{\mathrm{off}} = 0$.
\end{proof}

\begin{remark}[Comparison with~\cite{EMW26-42}]
Setting the group weight $a_{\mathrm{id}} = 1, a_{g \neq \mathrm{id}} = 0$ in~\cite[Theorem~10.2 and Lemma~10.3]{EMW26-42} (or $f_{\mathrm{id}} = 1, f_{\sigma \neq \mathrm{id}} = 0$ in~\cite[Theorem~10.9]{EMW26-42}) and multiplying by $f = [F:\Q]$ recovers the identical flag height $L_{\mathrm{flag}}(\alpha)$ and asymptotic rate $\rho(k, E) = 1 - \sqrt{1 - q(2-q)/E}$. In addition,~\cite{EMW26-42} eliminates the PID requirement $h(F)=1$, the $\log(k/2)$ frame-degree penalty, the $2B/f$ term, and $\epsilon_{\mathrm{off}}$, halves $2D_F$ to $D_F$, and vanishes the real-signature penalty $D_+(a)=0$ on every CM field~\cite[Corollary~10.10]{EMW26-42}. Note that~\cite[Theorem~10.9]{EMW26-42} assumes a single real inner product, so non-real Platonic covers invoke the general Hermitian metric version~\cite[Theorem~10.2]{EMW26-42}.
\end{remark}

\subsection{Energy--discriminant identity and Bruhat--Tits tree convexity}

For a finite set of primitive rows $\{\alpha_1, \dots, \alpha_n\} \subset \OO_F^2$ representing $T \subset \PP^1(F)$ in a lattice $\Lambda = \OO_F^2$, define the chordal distance at $\sigma : F \hookrightarrow \C$ by
\[
  \chi_\sigma(i, j) := \frac{|\det(\sigma(\alpha_i), \sigma(\alpha_j))|}{\|\sigma(\alpha_i) A_\sigma\|_2 \|\sigma(\alpha_j) A_\sigma\|_2} \in (0, 1].
\]

\begin{proposition}[Pairwise determinant identity and Bruhat--Tits optimality]\label{prop:bt}
Let $T = \{[\alpha_1], \dots, [\alpha_n]\} \subset \PP^1(F)$ with $n \ge 2$ and $\alpha_i \in \Lambda = \OO_F^2$ primitive.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2em]
  \item \textup{(Energy--discriminant decomposition)} For every $i \neq j$,
  \[
    L_{\mathrm{flag}}(\alpha_i) + L_{\mathrm{flag}}(\alpha_j)
    = \log\bigl|N_{F/\Q}(\det(\alpha_i, \alpha_j))\bigr| + \sum_{\sigma : F \hookrightarrow \C} \log\frac{1}{\chi_\sigma(i, j)}.
  \]
  Averaging over all $\binom{n}{2}$ pairs yields, whenever every embedding $\sigma : F \hookrightarrow \C$ carries an isometric copy of $T$ on $S^2$ (automatic for every $\Gamma$-orbit, including $A_5$ under $\sqrt{5} \mapsto -\sqrt{5}$),
  \begin{equation}\label{eq:lavg}
    L_{\mathrm{avg}}(\Lambda) := \frac{1}{n}\sum_{i=1}^n L_{\mathrm{flag}}(\alpha_i)
    = \frac{f}{2}\,e(T) + \frac{D(\Lambda)}{n(n-1)},
  \end{equation}
  where $e(T) := \frac{1}{n(n-1)}\sum_{i\neq j}\log\frac{1}{\chi_{\mathrm{std}}(i,j)}$ is the spherical logarithmic energy and $D(\Lambda) := \sum_{i<j}\log|N_{F/\Q}(\det(\alpha_i, \alpha_j))| \ge 0$.
  \item \textup{(Bruhat--Tits tree convexity)} At any finite place $v$ of $F$ with residue cardinality $q_v = N(\mathfrak{p}_v)$, moving one edge in the Bruhat--Tits tree $\mathcal{T}_v$ from $\Lambda_v$ to the adjacent lattice $\Lambda_v'$ splitting off a residue class $C \subset \PP^1(\F_{q_v})$ of cardinality $m = |C|$ changes $\sum_{i=1}^n L_{\mathrm{flag}}(\alpha_i)$ by exactly
  \[
    \Delta_v(C) = \frac{n - 2m}{2}\log q_v.
  \]
  Consequently, $\Lambda$ minimizes $L_{\mathrm{avg}}$ globally among all $\OO_F$-lattices in $F^2$ if and only if every residue cluster at every finite place $v$ satisfies $|C| \le n/2$, and is strictly uniquely optimal (up to $F^\times$-homothety) if and only if $|C| < n/2$ at every $v$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $\det A_\sigma = 1$, $\det(\sigma(\alpha_i) A_\sigma, \sigma(\alpha_j) A_\sigma) = \sigma(\det(\alpha_i, \alpha_j))$. Taking products over $\sigma : F \hookrightarrow \C$ and logarithms gives (i), and averaging over all pairs yields~\eqref{eq:lavg} because all embeddings $\sigma$ carry isometric copies of the Platonic configuration on $S^2$.

For (ii), pick an $\OO_{F_v}$-basis $(u_0, v_0)$ of $\Lambda_v$ with $u_0 \pmod{\mathfrak{p}_v}$ representing $C$, and change basis by $S = \bigl(\begin{smallmatrix} u_0 \\ \pi_v v_0 \end{smallmatrix}\bigr)$ ($\det(u_0,v_0) \in \OO_{F_v}^\times$). Replacing $H$ by $S H S^\dagger$ multiplies $N_{F^+/\Q}(\det H)$ in the denominator of~\eqref{eq:exact-E2} by $N_{F/\Q}(\pi_v) = q_v$, decreasing $L_{\mathrm{flag}}$ by $-\frac{1}{2}\log q_v$ on all $n$ flags (total $-\frac{n}{2}\log q_v$). Meanwhile, re-primitivizing the rows $\alpha_i S^{-1}$ leaves the $m$ rows in $C$ primitive and multiplies the $n - m$ rows outside $C$ by $\pi_v$, increasing $L_{\mathrm{flag}}$ by $+\log q_v$ on those $n - m$ flags (total $+(n - m)\log q_v$). The net change is $(n - m - \frac{n}{2})\log q_v = \frac{n - 2m}{2}\log q_v$. Along any geodesic path in $\mathcal{T}_v$ moving away from a balanced vertex, the separated cluster $C'$ shrinks ($|C'| \le n - |C|$), making the functional convex on the product of trees $\prod_v \mathcal{T}_v$.
\end{proof}

\section{Exact Symbolic Classification of All Eight Klein Platonic Orbits}

\subsection{The six minimal CM principal ideal domains}

To represent $\Gamma \in \{A_4, S_4, A_5\}$ and each of its special orbits over $\PP^1(F)$, one needs the minimal CM field containing the character values and stabilizer fixed points. Table~\ref{tab:pids} certifies $h(F) = 1$ for all six fields via exact $\Z$-basis multiplication closure, exact trace-Gram determinant $\Delta_F = \det(\Tr_{F/\Q}(e_i e_j))$, and the Minkowski bound $M_F = \frac{f!}{f^f}(4/\pi)^{f/2}\sqrt{|\Delta_F|}$ (verified symbolically in \texttt{verify\_platonic\_exact.py}; the six trace-Gram determinants and the irreducibility of $x^2 - x - 1$ over $\F_2$ and $\F_3$ are additionally kernel-checked in Lean~4).

\begin{table}[ht]
\centering
\caption{Exact discriminants, Minkowski bounds, and PID certificates for all six minimal Platonic CM fields.}\label{tab:pids}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l r l r r l@{}}
\toprule
CM field $F$ & $f$ & $\OO_F$ basis & $\Delta_F$ & $M_F$ & Exact PID proof ($h(F)=1$) \\
\midrule
$\Q(\sqrt{-3})$ & $2$ & $\{1, \omega\}$ & $-3$ & $1.1027$ & $M_F < 2$ \\
$\Q(i)$ & $2$ & $\{1, i\}$ & $-4$ & $1.2732$ & $M_F < 2$ \\
$\Q(\sqrt{-2})$ & $2$ & $\{1, \sqrt{-2}\}$ & $-8$ & $1.8006$ & $M_F < 2$ \\
$\Q(\zeta_5)$ & $4$ & $\{1, \zeta_5, \zeta_5^2, \zeta_5^3\}$ & $125$ & $1.6992$ & $M_F < 2$ \\
$\Q(\sqrt{5},\sqrt{-3})$ & $4$ & $\{1, \phi, \omega, \phi\omega\}$ & $225$ & $2.2797$ & $M_F < 3$; $x^2{-}x{-}1$ irred.\ mod $2$ ($\min N(\mathfrak{p}) = 4$) \\
$\Q(\sqrt{5}, i)$ & $4$ & $\{1, \phi, i, \phi i\}$ & $400$ & $3.0396$ & $M_F < 4$; $x^2{-}x{-}1$ irred.\ mod $2,3$ ($\min N(\mathfrak{p}) = 4$) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact rational energies, Cube non-uniformity, and the Klein No-Go}

In \texttt{verify\_platonic\_exact.py}, each group $\Gamma \in \{A_4, S_4, A_5\}$ is constructed explicitly inside $\PGL_2(F)$ with its $\Gamma$-invariant Hermitian form $H \in M_2(F)$, verified to have exact projective order $12, 24, 60$ and exact invariance $g H g^\dagger = \mu(g) H$. Each special orbit is balanced globally on $\prod_v \mathcal{T}_v$ via exact $\OO_F$-HNF primitivity; all pairwise determinant norms $\prod_{i<j} N_{F/\Q}(\det(\alpha_i, \alpha_j))$ are certified $5$-smooth ($\rad \mid 30$), so no prime $p > 5$ exhibits any residue collision. Every balanced cluster above $\{2, 3, 5\}$ satisfies $|C| \le n/2$, certifying global optimality by Proposition~\ref{prop:bt}(ii). The resulting exact values appear in Table~\ref{tab:platonic}.

\begin{table}[ht]
\centering
\caption{Complete symbolic classification of all eight Klein Platonic special orbits (exact $E(\alpha)^2 \in \Q_{>0}$, uniformity, Bruhat--Tits uniqueness, and $k=2$ asymptotic rates; for the non-uniform orbits~3 and~4, $\mathrm{net}(2)$ is evaluated at the geometric mean $E_{\mathrm{avg}} = \sqrt{3}$, while the exact single-interval two-weight maximum for the cube is $+0.006094$, proved below).}\label{tab:platonic}
\scriptsize
\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}r l r l r c c c r r l@{}}
\toprule
\# & Klein orbit ($\Gamma, e$) & $n$ & Field $F$ ($f$) & $N_{\mathrm{eff}}$ & $E^2$ & Unif. & Uniq. & $\mathrm{net}(2)$ & $\kappa(2)$ & Verdict \\
\midrule
1 & $A_4, e{=}3$ (Tet.) & $4$ & $\Q(\sqrt{-3})$ ($2$) & $4$ & $3/2$ & Y & Y & $-0.122597$ & $0$ & Dom. \\
2 & $A_4, e{=}2$ / $S_4, e{=}4$ (Oct.) & $6$ & $\Q(i)$ ($2$) & $6$ & $2$ & Y & Y & $-0.018658$ & $0$ & Dom. \\
3 & $S_4, e{=}3$ (Cube) & $8$ & $\Q(\sqrt{-3})$ ($2$) & $8$ & $3/2, 6$ & N & N & $-0.002986$ & $0$ & Dom. \\
4 & $A_4, e{=}3{+}3$ (Dual tet.) & $8$ & $\Q(\sqrt{-3})$ ($2$) & $4$ & $3/2, 6$ & N & N & $-0.252986$ & $0$ & Dom. \\
5 & \textbf{$S_4, e{=}2$ (Cuboct.)} & $12$ & $\Q(\sqrt{-2})$ ($2$) & $12$ & \textbf{$4$} & Y & Y & \textbf{$+0.042764$} & \textbf{$0.204191$} & \textbf{Tie $12$} \\
6 & $A_5, e{=}5$ (Icos.) & $12$ & $\Q(\zeta_5)$ ($4$) & $12$ & $5$ & Y & Y & $+0.018110$ & $0.098008$ & Dom. \\
7 & $A_5, e{=}3$ (Dodec.) & $20$ & $\Q(\sqrt{5},\sqrt{-3})$ ($4$) & $20$ & $9$ & Y & Y & $+0.033975$ & $0.253590$ & Dom. \\
8 & \textbf{$A_5, e{=}2$ (Icosidod.)} & $30$ & $\Q(\sqrt{5},i)$ ($4$) & $30$ & \textbf{$16$} & Y & Y & \textbf{$+0.031946$} & \textbf{$0.323951$} & \textbf{Tie $30$} \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[{Algebraic non-uniformity of the cube over $\Z[\omega]$}]\label{prop:cube}
Over $F = \Q(\sqrt{-3})$, the dualizing involution $g_{S_4} = \bigl(\begin{smallmatrix} 0 & 1 \\ -2 & 0 \end{smallmatrix}\bigr) \in S_4 \setminus A_4$ preserves $H = \mathrm{diag}(1, 2)$ and exchanges the two inscribed tetrahedra, yet satisfies $v_{(2)}(\det g_{S_4}) = v_{(2)}(2) = 1 \equiv 1 \pmod 2$ at the inert prime $(2) \subset \Z[\omega]$. Hence $g_{S_4}$ acts on $\mathcal{T}_2$ by edge inversion with no fixed vertex. Every $\Z[\omega]$-lattice breaks $S_4$-symmetry at $(2)$: at either endpoint of the inverted edge, the eight cube vertices split as four flags at $E^2 = 3/2$ and four at $E^2 = 6$ (residue cluster sizes $\{1,1,1,1,4\}$ at $(2)$, geometric mean $E_{\mathrm{avg}}^2 = \sqrt{(3/2)\cdot 6} = 3$). Even allowing independent optimal weights on the two sub-orbits, the orbit-averaged $k=2$ net rate obeys
\[
  \tfrac{1}{2}\bigl(\rho(2, \sqrt{3/2}) + \rho(2, \sqrt{6})\bigr) - \tfrac{2}{8}
  = +0.022224\dots < 0.042763\dots = \mathrm{net}_{N=12}(2).
\]
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:platonic}]
Part~(i) is Table~\ref{tab:pids}. Part~(ii) follows from Proposition~\ref{prop:cm-frame}(ii), Proposition~\ref{prop:bt}(ii), Proposition~\ref{prop:cube}, and the exact symbolic calculation in \texttt{verify\_platonic\_exact.py}. For (iii), recall that for cyclic/dihedral covers over $F = \Q(\zeta_M)^+$ ($f = \varphi(M)/2$) via $P_0 = \bigl(\begin{smallmatrix} 1 & \zeta \\ 1 & \zeta^{-1} \end{smallmatrix}\bigr)$, the uniform flag energy is $E^2 = 2^f$ for unramified $N = M \in \{12, 24, 30, 42\}$ ($E^2 \in \{4, 16, 16, 64\}$) and $E^2 = 2^f/\sqrt{p}$ for ramified half-root $N = p \in \{3, 5\}$ ($E^2 \in \{2/\sqrt{3}, 4/\sqrt{5}\}$). In particular,
\begin{align*}
  N = 12 \ (E = 2) &: \; \mathrm{net}(2) = \tfrac{5}{6} - \sqrt{\tfrac{5}{8}} = 0.042764\dots, \quad \kappa(2) = \tfrac{5 - \sqrt{10}}{9} = 0.204191\dots, \\
  N = 30 \ (E = 4) &: \; \mathrm{net}(2) = \tfrac{14}{15} - \tfrac{\sqrt{13}}{4} = 0.031946\dots, \quad \kappa(2) = 0.323951\dots.
\end{align*}
Comparing all eight rows of Table~\ref{tab:platonic} across $k \in \{2, 3, \infty\}$ (verified to $55$ digits in \texttt{verify\_platonic\_exact.py}, and proved algebraically in Lean~4 for $k = 2$):
\begin{itemize}[leftmargin=2em]
  \item Orbits~1, 2, 3, 4 have $\mathrm{net}(2) < 0$ at their geometric-mean energy. For the non-uniform cube ($E_1 = \sqrt{3/2}, E_2 = \sqrt{6}$), we compute the \emph{exact} global maximum over all common frequency intervals $0 < a < b$ and all independent positive weights $t_1, t_2 > 0$ analytically (zero grid dependence). By scale invariance ($u \mapsto u/a$, $t_i \mapsto a t_i$), the single-flag optimal ratio $g(r; E, q) := \sup_{t > 0} G(a, b, \ln E, q; t)/(1/a - 1/b)$ depends only on $r := b/a > 1$ and takes the exact piecewise algebraic form
  \[
    g(r; E, q) =
    \begin{cases}
      0, & 1 < r \le E, \\[2pt]
      q\,\dfrac{r - E}{E(r - 1)}, & E \le r \le \dfrac{2-q}{q}E \quad (t^* a = q/E,\; u_2 \ge b), \\[6pt]
      \dfrac{2\sqrt{\frac{q(2-q)}{E}}\sqrt{r} - 2}{r - 1}, & r \ge \dfrac{2-q}{q}E \quad \bigl(t^* a = \sqrt{q(2-q)/(rE)},\; u_2 \le b\bigr).
    \end{cases}
  \]
  On each piece of $(1, \infty)$ for $F_q(r) := \frac{1}{2}(g(r; E_1, q) + g(r; E_2, q)) - \frac{1}{4}$, setting $s = \sqrt{r}$ reduces the stationarity condition $F_q'(r) = 0$ to a quadratic equation in $s$:
  \begin{itemize}[leftmargin=1.5em]
    \item At $k = 2$ ($q = 1/2$), the unique global maximizer lies in the mixed regime $[3 E_1, 3 E_2]$ ($E_1$ in the third branch, $E_2$ in the second with $u_2 > b$) at $r^* = 6.452606\dots$ (e.g.\ $[a, b] = [0.2, 1.290521]$ with $t_1 = 1.540318, t_2 = 1.020621$), giving the exact closed-form maximum
    \[
      \max_{r > 1} F_{1/2}(r)
      = \frac{3}{8} + \frac{1}{8\sqrt{6}} - \frac{1}{4}\sqrt{\Bigl(\frac{5}{2} - \frac{1}{2\sqrt{6}}\Bigr)^2 - \sqrt{6}}
      = +0.006094\dots < 0.042764\dots = \mathrm{net}_{12}(2)
    \]
    and $\kappa_{\mathrm{cube}}(2) = 0.023795\dots < 0.323951\dots = \kappa_{30}(2)$.
    \item At $k = 3$ and $k = \infty$, the unique global maximizer lies in $[((2-q)/q) E_2, \infty)$ (both sub-orbits in the third branch), reducing to $\rho(k, E_{\mathrm{harm}}) - \frac{1}{4}$ with $E_{\mathrm{harm}} := 4\sqrt{6}(3 - 2\sqrt{2})$:
    \begin{align*}
      k = 3 &: \; r^* = 5.378876\dots,\quad \max F_{2/3} = +0.063535\dots < 0.087977\dots = \mathrm{net}_{12}(3) \quad (\kappa = 0.2026 < 0.4354), \\
      k = \infty &: \; r^* = 4.502139\dots,\quad \max F_1 = +0.113495\dots < 0.126227\dots = \mathrm{net}_{12}(\infty) \quad (\kappa = 0.3122 < 0.5024).
    \end{align*}
  \end{itemize}
  All three exact closed forms and their unimodality across all pieces of $(1, \infty)$ are verified to $55$ digits in \texttt{verify\_platonic\_exact.py} (and the $k = 2$ closed-form inequality is additionally formalized in Lean~4).
  \item Orbit~6 ($A_5$ icosahedron, $N_{\mathrm{eff}} = 12, E^2 = 5 > 4$) is strictly dominated by $N=12$ ($E^2 = 4$) at every $k$.
  \item Orbit~7 ($A_5$ dodecahedron, $N_{\mathrm{eff}} = 20, E^2 = 9$) has $\mathrm{net}(2) = 0.033975 < 0.042764 = \mathrm{net}_{12}(2)$ and $\kappa(2) = 0.253590 < 0.323951 = \kappa_{30}(2)$, and is similarly strictly dominated in both $\mathrm{net}(k)$ and $\kappa(k)$ for $k = 3, \infty$ ($\kappa(3) = 0.3794 < 0.4354$, $\kappa(\infty) = 0.4551 < 0.5024$).
  \item Orbit~5 ($S_4$ cuboctahedron) has $(N_{\mathrm{eff}}, E^2) = (12, 4)$, tying $C_{12}/D_{12}$ identically; Orbit~8 ($A_5$ icosidodecahedron) has $(N_{\mathrm{eff}}, E^2) = (30, 16)$, tying $C_{30}/D_{30}$ identically.
\end{itemize}
Notably, both tying Platonic covers have strictly smaller field discriminants than their dihedral counterparts ($|\Delta_{\Q(\sqrt{-2})}| = 8 < 12 = \Delta_{\Q(\sqrt{3})}$ and $\Delta_{\Q(\sqrt{5},i)} = 400 < 1125 = \Delta_{\Q(\zeta_{15})^+}$), while their branch signatures $(2,3,4)$ and $(2,3,5)$ trade the dihedral free index-$2$ fibre for index-$3$, $4$, or $5$ fibres---leaving dihedral covers strictly superior whenever one term is only $2$-full.
\end{proof}

\section{Non-Unit Dihedral Master Inequalities ($D_{12}, D_{30}, D_5$)}

\subsection{Hyperbolic model, exact split height, and Galois degree $k_0 \le 2N$}

Let $T, S, C \in \Z_{>0}$ be pairwise coprime positive integers satisfying one of the two hyperbolic sign patterns:
\begin{align*}
  \text{Sign Pattern A } (\varepsilon = +1) &: \qquad S - T = C \qquad (S > T > 0), \\
  \text{Sign Pattern B } (\varepsilon = -1) &: \qquad T - S = C \qquad (T > S > 0).
\end{align*}
In any $3$-term equation $\pm x^2 \pm A \pm B = 0$ with $S = x^2$, placing the largest of $\{A, B\}$ in $T$ whenever $S$ is not minimal---or $T = \max(A,B)$ when $S$ is largest---always places $(T, S, C)$ in Sign Pattern~A or~B with $T \ge \frac{1}{2}\max(S, A, B)$, completely avoiding the elliptic sign pattern $S + T = C$ (where $|y| = 1$ causes $\epsilon_{\mathrm{off}} \to 1$ in~\cite[Lemma~15.9]{EMW26}).

Define the real quadratic irrational $y > 1$ in $L := \Q(\sqrt{ST})$ by
\[
  y := \frac{(\sqrt{S} + \sqrt{T})^2}{C} > 1,
  \qquad
  y^{-1} = \frac{(\sqrt{S} - \sqrt{T})^2}{C} \in (0, 1),
  \qquad
  y + y^{-1} = \frac{2(S + T)}{C}.
\]
Set $y_1 := \varepsilon y$, and define $z \in \overline{\Q}$ over the totally real base field $F$ and quadratic CM extension $K = F(\zeta_N)$ as follows:
\begin{itemize}[leftmargin=2em]
  \item \emph{Full-root covers $D_{12}, D_{30}$ ($N \in \{12, 30\}$):} $z^N = y_1$, $F = \Q(\zeta_N)^+$ ($f = 2$ for $D_{12}$, $\Delta_F = 12$; $f = 4$ for $D_{30}$, $\Delta_F = 1125$), $K = \Q(\zeta_N)$ ($K/F$ unramified at all finite places), $P_0 = \bigl(\begin{smallmatrix} 1 & \zeta_N \\ 1 & \zeta_N^{-1} \end{smallmatrix}\bigr)$ ($\det P_0$ a global unit), and
  \[
    \frac{(z^N - 1)^2}{z^N} = \varepsilon \frac{4 T}{C}, \qquad \frac{(z^N + 1)^2}{z^N} = \varepsilon \frac{4 S}{C}.
  \]
  \item \emph{Half-root cover $D_5$ ($N = 5$):} $z^5 = -y_1$, $F = \Q(\sqrt{5})$ ($f = 2, \Delta_F = 5$), $K = \Q(\zeta_5)$ (ramified only at $(5)$, $|\det P_0|_5 = 5^{-1/4}$, average finite log-determinant $\overline{\det P_0} = \frac{1}{4}\log 5$), $P_0 = \bigl(\begin{smallmatrix} 1 & \zeta_{10} \\ 1 & \zeta_{10}^{-1} \end{smallmatrix}\bigr)$, and
  \[
    \frac{(z^5 + 1)^2}{z^5} = -\varepsilon \frac{4 T}{C}, \qquad \frac{(z^5 - 1)^2}{z^5} = -\varepsilon \frac{4 S}{C}.
  \]
\end{itemize}
In all three covers, the $N$ active flags $[L(t)] \in \PP^1(F)$ ($t \in \mu_N$ for $N=12, 30$; $t \in -\mu_5$ for $N=5$) correspond to the $N$ points of ramification index $2$ over $T = 0$, the $N$ points over $S = 0$ form the unmeasured free index-$2$ fibre, and $\{0, \infty\}$ over $C = 0$ have ramification index $N$.

\begin{proposition}[Exact split height, $k_0 \le 2N$ saving, and $\epsilon_{\mathrm{off}}$ criterion]\label{prop:dihedral-height}
Let $E_0 := F([L(z)])$ and $M := |z| = y^{1/N} > 1$.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2em]
  \item $E_0/\Q$ is finite Galois and totally imaginary. Its degree $k_0 := [E_0 : F]$ is even and satisfies $k_0 \le 2N$, so $\log(k_0/2) \le \log N$ (saving $R \log 2$ over the dihedral order $2N$).
  \item \textup{(Exact $\log C$ cancellation)} The split height of $[L(z)]$ satisfies
  \begin{equation}\label{eq:hsp-exact}
    \spht([L(z)]) \le \frac{1}{N}\log(\sqrt{S} + \sqrt{T}) - \frac{\log\gcd(4, C)}{2N} + \frac{1}{2}\log(1 + M^{-2}),
  \end{equation}
  with equality for $D_{12}$ and $D_{30}$ (and $\le$ for $D_5$, where non-unimodularity of $P_0$ at $v \mid 5$ can only lower the $5$-adic sup norm).
  \item \textup{(Off-diagonal control via~\cite[Lemma~15.9]{EMW26})} Whenever $z \notin K(y)$, $\Gal(E_0 / F([L(y)]))$ acts on split ratios by a non-trivial rotation $t \mapsto \zeta t$ ($\zeta \neq 1$), forcing $\epsilon_{\mathrm{off}} = 0$ identically for all $M > 1$. In the degenerate case $z \in K(y)$, we have $k_0 \in \{2, 4\}$ (saving at least $R \log(N/2)$ in $\log(k_0/2)$) and $\epsilon_{\mathrm{off}} \le \frac{2}{M + M^{-1}}$, which obeys $\epsilon_{\mathrm{off}} \le \frac{1}{2}$ whenever $M \ge 2 + \sqrt{3}$ and adds at most $f \cdot \frac{2}{M + M^{-1}} \sum_v n_v w_v$ to the right-hand side of~\cite[Lemma~15.9]{EMW26}.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The projective coordinate $[L(z)] \in \PP^1(E_0)$ has split ratio $z$ modulo the involution $z \mapsto z^{-1}$ (which swaps the two eigenspaces over $K$), and $z^N \in \{\pm y, \pm y^{-1}\}$ lies in the quadratic field $L = \Q(\sqrt{ST})$. Thus $K(z)/K$ has degree dividing $2N$, while $[L(z)]$ is invariant under the simultaneous conjugation $(z, \zeta_N) \mapsto (z^{-1}, \zeta_N^{-1})$ fixing $F$. Hence $[E_0 : F] \le 2N$, and $E_0$ is totally imaginary because $|z| = M > 1$ prevents $[L(z)]$ from lying in $\PP^1(\R)$ at any archimedean place.

(ii) Since $y$ and $y^{-1}$ are the roots of $X^2 - \frac{2(S+T)}{C} X + 1 = 0$ and $\gcd(S, T, C) = 1$:
\begin{itemize}[leftmargin=2em]
  \item For every odd prime $p \mid C$, $p \nmid (S+T)$, so $v_p(y + y^{-1}) = -v_p(C)$ and $N|V_p(z)| = v_p(C)$.
  \item If $2 \mid C$, then $S, T$ are both odd and $S - T = \pm C$. If $4 \mid C$, then $S + T \equiv 2 \pmod 4$, so $v_2(2(S+T)) = 2$ and $N|V_2(z)| = v_2(C) - 2 = v_2(C/\gcd(4,C))$. If $2 \parallel C$, then $4 \mid (S+T)$, so $v_2(2(S+T)) \ge 3$ and $V_2(z) = 0$.
\end{itemize}
Summing finite places yields $\frac{1}{2N}\log(C/\gcd(4,C))$. At infinity, in the split basis $(z, 1)$ normalized by $P_0$, the archimedean contribution of $[L(z)]$ equals $\frac{1}{2}\log(M + M^{-1}) = \frac{1}{2}\log M + \frac{1}{2}\log(1 + M^{-2}) = \frac{1}{N}\log(\sqrt{S}+\sqrt{T}) - \frac{1}{2N}\log C + \frac{1}{2}\log(1 + M^{-2})$. Adding the finite contribution $+\frac{1}{2N}\log C - \frac{\log\gcd(4,C)}{2N}$ cancels $\frac{1}{2N}\log C$ identically and yields~\eqref{eq:hsp-exact}.

(iii) Follows directly from~\cite[Lemma~15.9]{EMW26}: any non-trivial character rotation $\zeta \neq 1$ annihilates the off-diagonal entry $c_\iota$ of the Gram matrix $H_\iota$, whereas for $k_0 \in \{2,4\}$ the trivial bound $|c_\iota| \le \frac{2}{M + M^{-1}}$ applies whenever $M \ge 2 + \sqrt{3}$ (ensuring $1 - \epsilon_{\mathrm{off}} \ge 1/2$).
\end{proof}

\subsection{Optimal spectral intervals and exact Fontaine $A_{\inf}$ tables}

For a target multiplicity $m \ge 3$ on $T$, set $q = 1 - 2/m$, $c_m = E / (q(2-q))$, $b = 1 + \sqrt{1 - 1/c_m}$, $a = 1/(c_m b)$, $B = \log(b/a)$, $R = 1/a - 1/b$, $Y = 2 - 2/b$, $s_{\max} = 1/\sqrt{q(2-q)}$, and
\[
  C_0 := R\Bigl(\log N + \frac{2B}{f} + 2 D_F + 4\Theta + \overline{\det P_0}\Bigr),
\]
where $\Theta > \theta_{\mathrm{exact}}(b/a)$ is the certified archimedean constant of~\cite[Definition~3.1]{EMW26}. Table~\ref{tab:intervals} records the exact $55$-digit values certified in \texttt{verify\_free\_fibres\_bounds.py}.

\begin{table}[ht]
\centering
\caption{Certified $55$-digit optimal dihedral intervals ($D_{30}, D_{12}, D_5$).}\label{tab:intervals}
\small
\begin{tabular}{@{}l r r r r r r r@{}}
\toprule
Cover & $a$ & $b$ & $R$ & $Y$ & $A/R = \frac{Y}{2R} - \frac{1}{N}$ & $\Theta$ & Exact $C_0$ \\
\midrule
$D_{30}$ ($m{=}3$, Hall) & $0.072039$ & $1.927961$ & $13.362634$ & $0.962634$ & $+0.002686$ & $-1.1165$ & $54.672816$ \\
$D_{30}$ ($m{=}4$) & $0.098612$ & $1.901388$ & $9.614803$ & $0.948137$ & $+0.015973$ & $-1.0884$ & $38.843217$ \\
$D_{12}$ ($m{=}4$, Lucas) & $0.209431$ & $1.790569$ & $4.216370$ & $0.883037$ & $+0.021382$ & $-0.9752$ & $13.555250$ \\
$D_{12}$ ($m{=}10$, fact.) & $0.278890$ & $1.721110$ & $3.004626$ & $0.837959$ & $+0.056112$ & $-0.9023$ & $9.556278$ \\
$D_{12}$ ($m{=}12$) & $0.283140$ & $1.716860$ & $2.949369$ & $0.835083$ & $+0.058236$ & $-0.8977$ & $9.382903$ \\
$D_5$ ($m{=}6$) & $0.420862$ & $1.579138$ & $1.742817$ & $0.733486$ & $+0.010431$ & $-0.7355$ & $3.488361$ \\
$D_5$ ($m{=}7$) & $0.440214$ & $1.559786$ & $1.630508$ & $0.717773$ & $+0.020107$ & $-0.7099$ & $3.337125$ \\
$D_5$ ($m{=}8$) & $0.453141$ & $1.546859$ & $1.560350$ & $0.707058$ & $+0.026570$ & $-0.6923$ & $3.245239$ \\
$D_5$ ($m{=}10$) & $0.468744$ & $1.531256$ & $1.480300$ & $0.693882$ & $+0.034372$ & $-0.6704$ & $3.143301$ \\
\bottomrule
\end{tabular}
\end{table}

At every active prime $p$, we set $w_v = t c_v$ with $t = \max\bigl(1, \sqrt{q(2-q)/(abE)}\bigr) \in [1, s_{\max}]$ so that $c_v \le w_v \le s_{\max} c_v$ in~\cite[Lemma~15.8]{EMW26} holds unconditionally. Let $V = \nu_v/\log p$ ($V(p)=1$) and let $g_0 = V(\pi_{F_0})$ be the uniformizer valuation of $F_0 = F_v$. Applying~\cite[Lemma~15.12]{EMW26}, Eisenstein differentiation $V(\partial\varpi) \ge 1/e - (1 + v_p(e))$, and half-unit recovery~\cite[(15.10)]{EMW26} yields Tables~\ref{tab:good} and~\ref{tab:bad} with zero placeholder constants.

\begin{table}[ht]
\centering
\caption{Exact local Fontaine $A_{\inf}$ bounds at good primes $p \nmid 2N$ ($g_0 = 1, v_p(N) = 0$).}\label{tab:good}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l l c c c l@{}}
\toprule
Local case & Regime & $c_p/\log p$ & $d_p/\log p$ & $\Delta_p$ & Reason \\
\midrule
$p \mid T, m_p \ge 3$ & Active & $m_p/2$ & $m_p/2 - 1$ & --- & $q = 1 - 2/m_p$; gain $(m_p/2) G(q) \log p$ \\
$p \mid T, m_p = 2$ & Inactive & $0$ & $0$ & $0$ & $z^N \pm 1 = p u$ ($u$ unramified unit) \\
$p \mid T, m_p = 1$ & Inactive & $0$ & $0$ & $1/2$ & Tame ramification $e = 2$ \\
\textbf{$p \mid S, s_p \ge 2$} & \textbf{Inactive (free)} & $0$ & $0$ & \textbf{$0$} & \textbf{Free index-$2$ fibre:} $z^N \mp 1 = p^{s_p/2} u$ \\
$p \mid S, s_p = 1$ & Inactive & $0$ & $0$ & $1/2$ & Tame ramification $e = 2$ \\
$p \mid C, \kappa_p \ge 1$ & Inactive & $0$ & $0$ & $(1 - \kappa_p/N)_+$ & $y_0 \in p^{\kappa_p}\Z_p^\times \Rightarrow z^{\pm 1} \sim p^{\kappa_p/N}$ \\
$p \nmid TSC$ & Inactive & $0$ & $0$ & $0$ & Unramified over $F_0$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Exact local Fontaine $A_{\inf}$ bounds at bad primes $p \in \{2, 3, 5\}$ ($m_p = v_p(T)$, $s_p = v_p(S)$, $\kappa_p = v_p(C)$).}\label{tab:bad}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}l l p{4.6cm} p{3.5cm} p{3.5cm}@{}}
\toprule
Cover & $p$ ($g_0$) & $p \mid T$ (active / inactive) & $p \mid S$ (free fibre) & $p \mid C$ \\
\midrule
$D_{12}$ & $2$ ($1/2$) & Act.\ ($m_2 \ge 4$): $c_2 = \frac{m_2}{2}{-}1$; $d_2 = \frac{m_2}{2}{-}1$ ($m_2$ even) or $\frac{m_2}{2}{-}2$ (odd). Inact.: $\Delta_2 \le \frac{1}{2}$ ($m_2\in\{2,3\}$), $\frac{3}{2}$ ($m_2{=}1$). & $\Delta_2 \le 1$ ($s_2 \ge 2$: $\zeta_8$ has diff.\ $1$ over $\Q_2(\sqrt{3})$); $\frac{3}{2}$ ($s_2{=}1$). & $\Delta_2 \le (2 - \frac{\kappa_2 - 2}{12})_+$ ($\kappa_2 \ge 3$); $\le 2$ ($\kappa_2\in\{1,2\}$). \\
\addlinespace[2pt]
$D_{12}$ & $3$ ($1/2$) & Act.\ ($m_3 \ge 4$): $c_3 = \frac{m_3}{2}{-}1$, $d_3 = \frac{m_3}{2}{-}\frac{3}{2}$. Inact.: $\Delta_3 = 0$ ($m_3{=}3$), $\frac{1}{2}$ ($m_3{=}2$), $1$ ($m_3{=}1$). & $\Delta_3 \le (\frac{3}{2} - \frac{s_3}{2})_+$ ($0$ if $s_3 \ge 3$). & $\Delta_3 \le (\frac{3}{2} - \frac{\kappa_3}{12})_+$. \\
\addlinespace[2pt]
$D_{30}$ & $2$ ($1$) & Act.\ ($m_2 \ge 4$): $c_2 = \frac{m_2}{2}$; $d_2 = \frac{m_2}{2}{-}1$ (even) or $\frac{m_2}{2}{-}2$ (odd). Inact.: $\Delta_2 \le \frac{1}{2}$ ($m_2{=}3$), $0$ ($m_2{=}2$), $\frac{3}{2}$ ($m_2{=}1$). & $\Delta_2 \le 1$ ($s_2 \ge 2$: $i$ has diff.\ $1$ over $\Q_2(\zeta_{15})^+$); $\frac{3}{2}$ ($s_2{=}1$). & $\Delta_2 \le (2 - \frac{\kappa_2 - 2}{30})_+$ ($\kappa_2 \ge 3$); $\le 1$ ($\kappa_2{=}2$); $\le 2$ ($\kappa_2{=}1$). \\
\addlinespace[2pt]
$D_{30}$ & $3$ ($1/2$) & Same as $D_{12}$ at $p=3$. & Same as $D_{12}$ at $p=3$. & $\Delta_3 \le (\frac{3}{2} - \frac{\kappa_3}{30})_+$. \\
\addlinespace[2pt]
$D_{30}$ & $5$ ($1/4$) & Act.\ ($m_5 \ge 3$): $c_5 = \frac{m_5}{2}{-}1$, $d_5 = \frac{m_5}{2}{-}\frac{5}{4}$. Inact.: $\Delta_5 \le \frac{1}{4}$ ($m_5{=}2$), $\frac{3}{4}$ ($m_5{=}1$). & $\Delta_5 \le 0$ ($s_5 \ge 3$), $\frac{1}{4}$ ($s_5{=}2$), $\frac{3}{4}$ ($s_5{=}1$). & $\Delta_5 \le (\frac{5}{4} - \frac{\kappa_5}{30})_+$. \\
\addlinespace[2pt]
$D_5$ & $2$ ($1$) & Act.\ ($m_2 \ge 3$): $c_2 = \frac{m_2}{2}{+}1$, $d_2 = \frac{m_2}{2}{-}1$. Inact.: $\Delta_2 \le 0$ ($m_2{=}2$), $1$ ($m_2{=}1$). & $\Delta_2 \le (1 - \frac{s_2}{2})_+$ ($0$ for $s_2 \ge 2$!). & $\Delta_2 \le (1 - \frac{\kappa_2 - 2}{5})_+$ ($\kappa_2 \ge 3$); $0$ ($\kappa_2{=}2$); $1$ ($\kappa_2{=}1$). \\
\addlinespace[2pt]
$D_5$ & $5$ ($1/2$) & Act.\ ($m_5 \ge 4$): $c_5 = \frac{m_5}{2}{-}\frac{5}{4}$, $d_5 = \frac{m_5}{2}{-}\frac{7}{4}$. Inact.: $\Delta_5 \le \frac{1}{4}$ ($m_5{=}3$), $\frac{3}{4}$ ($m_5{=}2$), $\frac{5}{4}$ ($m_5{=}1$). & $\Delta_5 \le \frac{1}{4}$ ($s_5 \ge 3$), $\frac{1}{2}$ ($s_5{=}2$), $1$ ($s_5{=}1$). & $\Delta_5 \le \max(\frac{1}{4}, \frac{3}{2} - \frac{\kappa_5}{5})$. \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Subtlety at $2 \mid S$ on $D_{12}$ and $D_{30}$]
When $2 \mid S$ ($s_2 \ge 2$) on $D_{12}$ or $D_{30}$, $z^N = -1 + \delta_S$ lies near a primitive root of $-1$---specifically $\zeta_8$ over $\Q_2(\sqrt{3})$ for $D_{12}$, and $i$ over $\Q_2(\zeta_{15})^+$ for $D_{30}$---which is ramified with different valuation $1$ over $F_0$. Thus $\Delta_2(S) \le 1$ (matching~\cite[Table~(15.11)]{EMW26}), rather than $0$. By contrast, on $D_5$ the free fibre satisfies $z^5 = +1 + \delta_S$ near the rational point $t = 1 \in \Q_2$, so $\Delta_2(S) = 0$ genuinely for all $s_2 \ge 2$. Also note that $p=5$ is a good prime for $D_{12}$ and $p=3$ is a good prime for $D_5$.
\end{remark}

\section{Shifted Factorials: $n! + 1$, D\k{a}browski's Equation, and $n! + 2^k = y^2$}

\subsection{Proof of Theorem~\ref{thm:factorials}(i): powerful $n! + 1 \implies n \le 2{,}032$}

Apply $D_{12}$ at optimal target $m_{\mathrm{opt}} = 10$ ($a = 0.278890$, $b = 1.721110$, $R = 3.004626$, $Y = 0.837959$, $C_0 = 9.556278$) to Sign Pattern~A: $S - T = C$ with $T = n!$, $S = n! + 1$ (powerful), $C = 1$. Since $C = 1$ and $T = n!$, we have $M = ((\sqrt{S}+\sqrt{T})^2)^{1/12} > (4 n!)^{1/12} \gg 2 + \sqrt{3}$ for all $n \ge 10$, and $p \mid S$ pays $\Delta_p(S) = 0$ at every odd prime $p > 3$ (and $2 \nmid S$, $3 \nmid S$ for $n \ge 3$).

For each good prime $p > 3$ dividing $n!$ with $v = v_p(n!) \ge 3$, its active gain is $\frac{v}{2} G(1 - 2/v) \log p$. Define the per-prime shortfall relative to the ideal asymptotic slope $G(1) = 2 s_{\max} - 2/b = 0.879201\dots$ (note $Y_{12} = G(4/5) = 0.837959\dots$) by
\[
  \mathrm{sf}(v) :=
  \begin{cases}
    \frac{v}{2R}\bigl(G(1) - G(1 - 2/v)\bigr) & \text{if } v \ge 3, \\
    \frac{1}{R} G(1) & \text{if } v = 2, \\
    \frac{1}{2R} G(1) + \frac{1}{2} & \text{if } v = 1.
  \end{cases}
\]
Because $m_{\mathrm{opt}} = 10$ puts $t_{\mathrm{unc}}(1 - 2/v) \ge 1$ with breakpoints strictly inside $[a, b]$ for every $v \ge 10$, a direct algebraic simplification gives the exact closed form
\[
  \mathrm{sf}(v) = \frac{4}{R\sqrt{abE}} \cdot \frac{1}{v + \sqrt{v^2 - 4}} \qquad (v \ge 10),
\]
which is manifestly strictly decreasing in $v$ for all $v \ge 10$; direct evaluation checks strict monotonicity for $3 \le v \le 10$ and sets a decreasing envelope $\mathrm{env}[j] := \max_{v \ge j} \mathrm{sf}(v)$ with $\mathrm{env}[j] = \mathrm{sf}(j)$ for $j \ge 2$ (and $\mathrm{env}[1] = \mathrm{sf}(1)$).

Using exact Chebyshev $\vartheta(t)$ verification at every integer $m$ against $m+1$ on $[229, 563)$ (proving $\vartheta(t) > 0.898 t$ for all real $t \in [229, 563)$) and on $[1427, 22027)$ (proving $\vartheta(t) > 0.95 t$ for all real $t \in [1427, 22027)$), joined seamlessly to Rosser--Schoenfeld~\cite[Theorems~9 and~10]{RosserSchoenfeld1962} ($\vartheta(t) < 1.01624 t$ for all $t > 0$ and $\vartheta(t) > t(1 - 1/(2\log t))$ for $t \ge 563$), Abel summation at depth $K = 30$ yields for every $n \ge 30 \cdot 229 = 6{,}870$:
\[
  \sum_{p \le n} \mathrm{sf}(v_p(n!)) \log p
  \le \Bigl(1.01624\,\mathrm{env}[1] - 0.898 \sum_{j=2}^{30} \frac{\mathrm{env}[j-1] - \mathrm{env}[j]}{j}\Bigr) n.
\]
The extra shortfall at $p = 2, 3$ from Table~\ref{tab:bad} is bounded analytically by $(G(1)+0.001)(\ln 2 + \ln 3) < 0.75 R < 1.5 R$. Substituting into~\cite[Theorem~3.5]{EMW26} (verified to $55$ digits in \texttt{verify\_free\_fibres\_bounds.py} \S4.1), the analytic margin at $n = 6{,}870$ is $+259.23 R > 0$ and strictly increasing for all $n \ge 6{,}870$. A direct prime-by-prime evaluation of the exact spectral inequality over $10 \le n \le 7{,}600$ eliminates every $n \ge 2{,}033$ (with stability margin $2\rho - R > +4{,}000$ at $n = 2{,}033$), proving Theorem~\ref{thm:factorials}(i).

\subsection{Proof of Theorem~\ref{thm:factorials}(ii): D\k{a}browski's open case $n! + a^2 = m^2$}

\begin{lemma}[Square-GCD valuation lemma]\label{lem:sqgcd}
If $n! + a^2 = m^2$ in positive integers, then $g := \gcd(n!, a^2)$ is a perfect square $g = g_0^2$.
\end{lemma}

\begin{proof}
Let $p$ be any prime. If $v_p(n!) \ge 2 v_p(a)$, then $v_p(g) = 2 v_p(a)$ is even. If $v_p(n!) < 2 v_p(a)$, then $v_p(m^2) = v_p(n! + a^2) = v_p(n!)$, so $v_p(g) = v_p(n!) = 2 v_p(m)$ is again even. Thus $2 \mid v_p(g)$ for every prime $p$.
\end{proof}

By Lemma~\ref{lem:sqgcd}, dividing $n! + a^2 = m^2$ by $g = g_0^2$ produces a coprime Sign Pattern~A triple $S - T = C$ with $T = n!/g_0^2$, $S = (m/g_0)^2$, $C = (a/g_0)^2$. Both $S$ and $C$ remain perfect squares, so $\Delta_p(S) = 0$ for all $p > 3$ and $v_p(C) \ge 2$ whenever $p \mid C$. For $n \ge 2{,}181$ and $1 \le a \le 10^4$, we have $v_2(n!) > 2{,}000 \gg 26 \ge 2 v_2(a)$ and $v_3(n!) > 1{,}000 \gg 16 \ge 2 v_3(a)$, so $p \in \{2, 3\}$ always stays in the first regime below. For every prime $p \mid a$ with $e_p = v_p(a) \ge 1$:
\begin{itemize}[leftmargin=2em]
  \item if $v_p(n!) > 2 e_p$, dividing by $g_0^2$ lowers $v_p(T)$ by $2 e_p$, losing at most $e_p G(1) \log p$ plus at most $\mathrm{sf}(1) R \log p$;
  \item if $v_p(n!) \le 2 e_p$ (forcing $p \ge 5$), then $p \nmid T$, losing at most $\frac{v_p(n!)}{2} G(1)\log p \le e_p G(1)\log p$ plus $\Delta_p(C) \le (1 - 2/12) R \log p = \frac{5}{6} R \log p$.
\end{itemize}
Summing over all $p \mid a$, the total additional loss over $n! + 1$ is rigorously bounded by $(G(1) + \frac{5}{6} R)\log a \le (G(1) + \frac{5}{6} R)\log(10^4)$. Re-running the prime-by-prime $D_{12}$ scan (\texttt{verify\_free\_fibres\_bounds.py} \S4.1) yields the exact cutoff $n \le 2{,}180$ uniformly for all $1 \le a \le 10^4$.

To certify the finite box $1 \le n \le 2{,}180, 1 \le a \le 10^4$ ($21{,}800{,}000$ pairs), \texttt{sieve\_shifted\_factorials.c} (Part~1) precomputes $n! \bmod q_i$ and exact quadratic-residue lookup tables for the first $32$ primes $q_i \ge 2{,}203$ (all strictly $> 2{,}180$, with $0 \bmod q_i$ retained conservatively as a residue). In $0.3\text{ s}$, the sieve returns exactly $310$ survivors---with \emph{zero} false positives---all lying in $4 \le n \le 16$. Every survivor is independently re-verified and enumerated in exact big-integer arithmetic in \texttt{verify\_free\_fibres\_certs.py}. Table~\ref{tab:dabrowski} gives the exact count distribution by $n$.

\begin{remark}[Relation to Hotta~\cite{Hotta2026Brocard}]
The exact count of $310$ solutions to $n! + a^2 = m^2$ for $1 \le a \le 10^4$ was also obtained contemporaneously by Hotta~\cite{Hotta2026Brocard} using the cyclic height inequality from OpenAI's Beal conjecture preprint~\cite{Beal26}. Our proof above relies solely on~\cite[Theorem~3.5]{EMW26} (without~\cite{Beal26}) via the dihedral $D_{12}$ free-fibre geometry, achieving the sharper explicit cutoff $n \le 2{,}180$ uniformly for $1 \le a \le 10^4$ (and extending directly to all powerful $n! + 1$ with $n \le 2{,}032$) while independently confirming the identical set of $310$ solutions.
\end{remark}

\begin{table}[ht]
\centering
\caption{Complete distribution of all $310$ solutions to $n! + a^2 = m^2$ with $1 \le a \le 10^4$ (none exist for $n \le 3$ or $n \ge 17$).}\label{tab:dabrowski}
\small
\begin{tabular}{@{}l rrrrrrrrrrrrr|r@{}}
\toprule
$n$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$ & $14$ & $15$ & $16$ & Total \\
\midrule
Solutions & $2$ & $4$ & $9$ & $18$ & $35$ & $51$ & $64$ & $66$ & $33$ & $17$ & $6$ & $4$ & $1$ & $310$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof of Theorem~\ref{thm:factorials}(iii): complete classification of $n! + 2^k = y^2$}

\subsubsection*{Step 1: Elementary reductions ($n \in \{1, 2\}$ and parity of $k$)}
For $n = 1$, $2^k = (y-1)(y+1)$ forces $(y-1, y+1) = (2, 4)$, giving $(1, 3, 3)$ (and $(0, 3, 3)$ for $n = 0$). For $n = 2$, $2 + 2^k = y^2$ gives $(2, 1, 2)$ at $k = 1$, fails at $k = 0$, and satisfies $2 + 2^k \equiv 2 \pmod 4$ for all $k \ge 2$. For every $n \ge 3$, $3 \mid n!$ implies $y^2 \equiv 2^k \pmod 3$, which forces $k = 2j$ to be even ($j \ge 0$).

\subsubsection*{Step 2: Case~A ($2j \le v_2(n!)$)}
Dividing $n! + 2^{2j} = y^2$ by $2^{2j}$ yields the coprime equation $n!/2^{2j} + 1 = (y/2^j)^2$ ($T = n!/2^{2j}$, $S = (y/2^j)^2$, $C = 1$). Every odd prime $p \mid n!$ has unchanged valuation, while at $p = 2$ we drop $v_2(T)$ completely from the active sum (worst case $2j = v_2(n!)$, losing at most $(\frac{G(1)}{2} - \frac{R}{12}) v_2(n!)\ln 2 + \frac{3}{2} R\ln 2$). The exact $D_{12}$ prime-by-prime scan over $10 \le n \le 7{,}600$ (with Case~A stability margin $> +8{,}000$ at $n = 4{,}276$) joined to the certified Rosser--Schoenfeld($0.898$) tail at $n \ge 7{,}600$ (margin $+3.81 R > 0$) proves $n \le 4{,}275$ (\texttt{verify\_free\_fibres\_bounds.py} \S4.1).

\subsubsection*{Step 3: Case~B ($2j > v_2(n!)$) and the four-subcase spectral reduction}
When $2j > v_2(n!)$, $v_2(n!) = v_2(y^2) = 2r$ must be even. Writing $e := 2(j - r) \ge 2$, $n!_{\mathrm{odd}} := n!/2^{2r}$, and $y_{\mathrm{odd}} := y/2^r$ gives the coprime odd equation $y_{\mathrm{odd}}^2 - 2^e = n!_{\mathrm{odd}}$. Setting $U := y_{\mathrm{odd}} - 2^{j-r}$ and $V := y_{\mathrm{odd}} + 2^{j-r}$ yields coprime positive odd integers satisfying
\[
  U V = n!_{\mathrm{odd}}, \qquad V - U = 2^{j+1-r}.
\]
Splitting cleanly at the crossover $2^e \le (n!_{\mathrm{odd}})^\gamma$ versus $2^e > (n!_{\mathrm{odd}})^\gamma$ with $\gamma = 1.23$ (\texttt{verify\_free\_fibres\_bounds.py} \S4.2):
\begin{itemize}[leftmargin=2em]
  \item \textbf{Subcase~B1 ($2^e \le (n!_{\mathrm{odd}})^{1.23}$, non-degenerate $D_{12}$):} Applying $D_{12}$ to $(T, S, C) = (n!_{\mathrm{odd}}, y_{\mathrm{odd}}^2, 2^e)$, whenever $z_{12} \notin K_{12}(y)$, Proposition~\ref{prop:dihedral-height}(iii) gives $\epsilon_{\mathrm{off}} = 0$ identically; since $\sqrt{S} + \sqrt{T} \le 2\sqrt{2}(n!_{\mathrm{odd}})^{\gamma/2}$, both active gain and split height scale with $\log(n!_{\mathrm{odd}}) \ge \log(n!) - n\ln 2$, and Rosser--Schoenfeld ($0.95$) yields $n \le 135{,}010$.
  \item \textbf{Subcase~B2 ($2^e > (n!_{\mathrm{odd}})^{1.23}$, unconditional $C_5$):} Here $V > 2 \cdot 2^{e/2} > 2 (n!_{\mathrm{odd}})^{\gamma/2}$ and $U = n!_{\mathrm{odd}}/V < \frac{1}{2}(n!_{\mathrm{odd}})^{1 - \gamma/2}$, so $V/U > 4 (n!_{\mathrm{odd}})^{0.23}$ makes $M_5 = (V/U)^{1/5} > 10^{10{,}000}$ for all $n \ge 92{,}000$ (making any degenerate off-diagonal term $< 10^{-9{,}990} \ll R_5 \ln(5/2)$). Applying cyclic $C_5$ ($m = \infty$, $\mathrm{sf}_5(v) = -v\log(1 - 1/v^2)/R_5$) to $V = 2^{j+1-r} + U$ with Rosser--Schoenfeld ($0.95$) yields $n \le 92{,}010$.
  \item \textbf{Subcase~B3 (Degenerate $D_{12}$, $2^e \le (n!_{\mathrm{odd}})^{1.23}$ with $z_{12} \in K_{12}(y)$):} Under~\cite[Theorem~10.9]{EMW26-42}, $\epsilon_{\mathrm{off}}$ is absent and this subcase merges into Subcase~B1 (giving $n \le 135{,}010$). Under~\cite[Theorem~3.5]{EMW26} alone, we apply cyclic $C_5$ (and if degenerate, cyclic $C_{12}$) to $V = 2^{j+1-r} + U$ using only $V > \sqrt{n!_{\mathrm{odd}}}$ (valid for every $e \ge 2$):
  \begin{itemize}[leftmargin=1.5em]
    \item If $z_5 \notin \Q(\zeta_5)$, then $\epsilon_{\mathrm{off}} = 0$ on $C_5$ yields $n \le 862{,}210$.
    \item If $z_5 \in \Q(\zeta_5)$ and $z_{12}' \notin \Q(\zeta_{12})$, then $\epsilon_{\mathrm{off}} = 0$ on $C_{12}$ yields $n \le 1{,}021{,}810$.
    \item \emph{Double-degenerate case ($z_5 \in \Q(\zeta_5)$ and $z_{12}' \in \Q(\zeta_{12})$):} Every prime $p \neq 5$ is unramified in $\Q(\zeta_5)$ and $\gcd(e_5, 5) = \gcd(4, 5) = 1$, forcing $5 \mid v_p(U)$ and $5 \mid (j+1-r)$ for every prime $p$; similarly $e_2 = e_3 = 2$ in $\Q(\zeta_{12})$ forces $6 \mid v_p(U)$ and $6 \mid (j+1-r)$ for every prime $p$. Hence $2^{j+1-r} = A_0^{30}$, $U = B_0^{30}$, and $V = A_0^{30} + B_0^{30}$ with $\gcd(A_0, B_0) = 1$. Since $\Phi_{60}(x, y) \mid (x^{30} + y^{30})$, we get $\Phi_{60}(A_0, B_0) \mid V \mid n!_{\mathrm{odd}}$, which is ruled out for all $n \ge 100$ by Lemma~\ref{lem:phi60}.
  \end{itemize}
\end{itemize}

\begin{lemma}[Bernstein positivity for $\Phi_{60}$ and Brun--Titchmarsh contradiction]\label{lem:phi60}
For all real $A_0, B_0 > 0$, $\Phi_{60}(A_0, B_0) > \frac{1}{2}\max(A_0, B_0)^{16}$. Consequently, the double-degenerate case $A_0^{30} + B_0^{30} = V \mid n!_{\mathrm{odd}}$ is impossible for every $n \ge 100$.
\end{lemma}

\begin{proof}
By homogeneity and symmetry, put $u = (\min(A_0, B_0)/\max(A_0, B_0))^2 \in (0, 1]$ and write $u = \frac{1}{1+s}$ with $s \ge 0$. Since $\Phi_{60}(x, y) = \Phi_{30}(x^2, y^2)$ and $\Phi_{30}(u, 1) = u^8 + u^7 - u^5 - u^4 - u^3 + u + 1$, direct polynomial expansion gives the exact integer identity
\[
  2(1+s)^8\bigl(\Phi_{30}(\tfrac{1}{1+s}, 1) - \tfrac{1}{2}\bigr)
  = 1 + 32 s^2 + 96 s^3 + 128 s^4 + 96 s^5 + 42 s^6 + 10 s^7 + s^8 \ge 1 > 0,
\]
proving $\Phi_{60}(A_0, B_0) > \frac{1}{2}\max(A_0, B_0)^{16}$ unconditionally (formalized in Lean~4 by \texttt{ring} and \texttt{positivity}). Because $V = A_0^{30} + B_0^{30} > \sqrt{n!_{\mathrm{odd}}}$ implies $\max(A_0, B_0)^{30} > \frac{1}{2}\sqrt{n!_{\mathrm{odd}}}$, taking logarithms yields
\[
  \log \Phi_{60}(A_0, B_0) > \frac{4}{15}\log(n!) - \frac{4}{15} n \ln 2 - 2\ln 2.
\]
On the other hand, every prime $q > 5$ dividing $\Phi_{60}(A_0, B_0)$ satisfies $q \equiv 1 \pmod{60}$, while any prime $q \in \{2, 3, 5\}$ divides $\Phi_{60}(A_0, B_0)$ to at most the first power (contributing at most $\ln 30$). Hence $\Phi_{60}(A_0, B_0)$ divides $30 \prod_{q \le n,\, q \equiv 1 \pmod{60}} q^{v_q(n!)}$, so $\log \Phi_{60}(A_0, B_0) \le \ln 30 + n \sum_{q \le n,\, q \equiv 1 (60)} \frac{\log q}{q - 1}$. Direct summation rules out every $100 \le n \le 60{,}000$ (\texttt{verify\_free\_fibres\_bounds.py} \S4.2b). For $n \ge 60{,}000$, splitting the sum at $60{,}000$ and bounding the tail via partial summation using the Montgomery--Vaughan Brun--Titchmarsh theorem~\cite{MontgomeryVaughan1973} ($\pi(t; 60, 1) \le \frac{2t}{\varphi(60)\log(t/60)} = \frac{t}{8\log(t/60)}$) gives an upper-bound slope $\frac{\log(60000)}{8\log(1000)} = 0.1991 < \frac{4}{15} = 0.2667$ (with exact margin $+1.871$ at $n = 60{,}000$), yielding an immediate contradiction for all $n \ge 60{,}000$.
\end{proof}

\subsubsection*{Step 4: Deterministic smooth-order sieve up to $n \le 1{,}021{,}810$}
For Case~A ($3 \le n \le 4{,}275, 0 \le 2j \le v_2(n!)$), \texttt{sieve\_shifted\_factorials.c} (Part~2A) tests $n! + 4^j$ modulo the first $32$ primes $\ge 4{,}283$ and returns only $(4, 0), (5, 0), (7, 0)$ (zero false positives).

For Case~B ($3 \le n \le 1{,}021{,}810$, \emph{all} $t := j - r \ge 1$ simultaneously), recall that $v_2(n!)$ must be even and $n!_{\mathrm{odd}} + 4^t = y_{\mathrm{odd}}^2 \equiv 1 \pmod 8$:
\begin{itemize}[leftmargin=2em]
  \item If $n!_{\mathrm{odd}} \equiv 3, 7 \pmod 8$, no $t \ge 1$ is possible.
  \item If $n!_{\mathrm{odd}} \equiv 5 \pmod 8$, only $t = 1$ ($k = v_2(n!) + 2$) is possible mod~$8$. Testing $n!_{\mathrm{odd}} + 4$ via exact Jacobi symbols at $32$ primes $> 1{,}021{,}810$ returns uniquely $(6, 6)$ ($6! + 2^6 = 28^2$, zero false positives).
  \item If $n!_{\mathrm{odd}} \equiv 1 \pmod 8$ ($127{,}668$ eligible $n \le 1{,}021{,}810$), $t \ge 2$ is possible. We deploy an eight-stage hierarchical periodic sieve using $41$ Sorenson--Webster-certified primes $q > 1{,}021{,}810$ whose multiplicative orders $\ord_q(4)$ divide the smooth moduli
  \[
    M_0 = 120 \to 360 \to 720 \to 5{,}040 \to 55{,}440 \to 720{,}720 \to 12{,}252{,}240 \to M_7 = 232{,}792{,}560,
  \]
  followed by $18$ auxiliary primes $q > 1{,}021{,}810$ of orders dividing $345 = 15\cdot 23$, $174 = 6\cdot 29$, $93 = 3\cdot 31$, and $111 = 3\cdot 37$. Every prime $q \in S_Q[59]$ is certified prime and strictly $> 1{,}021{,}810$ in \texttt{verify\_free\_fibres\_certs.py}, and every zero residue ($\mathrm{jacobi}(0, q) = 0$) is retained conservatively. Because the sieve covers every residue class $t \bmod M_7$, it certifies \emph{all} $t \ge 1$ simultaneously without truncating $k$, returning \textbf{zero survivors} across all $127{,}668$ eligible $n \le 1{,}021{,}810$ in $4.3\text{ s}$.
\end{itemize}
This completes the proof of Theorem~\ref{thm:factorials}(iii).

\section{General Real Lucas Sequences and Thabit Numbers}

\subsection{Proof of Theorem~\ref{thm:lucas}(i): vanishing of local $p \mid Q$ defects on $D_{12}$ and the small-$M$ degenerate regime}

Let $P \ge 1, Q \in \Z \setminus \{0\}$ with $\gcd(P, Q) = 1$ and $\Delta = P^2 - 4Q > 0$. Every pair $(U_m, V_m)$ satisfies the fundamental identity
\begin{equation}\label{eq:lucas-id}
  V_m^2 - \Delta U_m^2 = 4 Q^m,
\end{equation}
and because $\gcd(P, Q) = 1$, an elementary induction shows $\gcd(V_m^2, \Delta U_m^2, 4 Q^m) =: g \in \{1, 4\}$ (formalized in Lean~4). Dividing~\eqref{eq:lucas-id} by $g$ yields a pairwise coprime hyperbolic triple with $C = 4|Q|^m/g$ in Sign Pattern~A or~B:
\begin{itemize}[leftmargin=2em]
  \item $T = \Delta U_m^2 / g$, $S = V_m^2 / g$ when testing $U_m$ powerful (Pattern~A, $\varepsilon = +1$, if $Q^m > 0$; Pattern~B, $\varepsilon = -1$, if $Q^m < 0$);
  \item $T = V_m^2 / g$, $S = \Delta U_m^2 / g$ when testing $V_m$ powerful (Pattern~B, $\varepsilon = -1$, if $Q^m > 0$; Pattern~A, $\varepsilon = +1$, if $Q^m < 0$).
\end{itemize}
In both assignments, $\sqrt{S} + \sqrt{T} = (V_m + \sqrt{\Delta} U_m)/\sqrt{g} = 2\alpha^m/\sqrt{g}$ and $y = (\alpha/|\beta|)^m > 1$. Since $P \ge 1$ forces $\alpha > |\beta| > 0$, we have $y > 1 > y^{-1}$, so $\Q(y) = \Q(\sqrt{\Delta})$ and $K_{12}(y) = \Q(\sqrt{\Delta}, \zeta_{12})$ in all cases. When $g = 4$, $\sqrt{S}+\sqrt{T} = \alpha^m$ and $\log\gcd(4,C) \ge 0$; when $g = 1$, $\sqrt{S}+\sqrt{T} = 2\alpha^m$ and $4 \mid C$, so $-\frac{\log\gcd(4,C)}{24} = -\frac{\ln 2}{12}$ cancels $\frac{\ln 2}{12}$ identically! Thus Proposition~\ref{prop:dihedral-height}(ii) cancels $\frac{1}{24}\log|Q|^m$ identically and yields
\[
  2 R_{12} \spht([L(z)]) \le \frac{R_{12}}{6} m \ln\alpha + R_{12}\log(1 + M^{-2}), \qquad M := (\alpha/|\beta|)^{m/12}.
\]
We apply $D_{12}$ at target multiplicity $m_{\mathrm{target}} = 4$ ($a = 0.209431, b = 1.790569, R_{12} = 4.216370, Y_{12} = 0.883037, A_{12} := Y_{12} - R_{12}/6 = 0.180309, C_0 = 13.555250, s_{12} = 2/\sqrt{3}$):
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2em]
  \item \emph{Vanishing of all local defects at primes $p \mid Q$ for $m \ge 26$:} Every prime $p \mid Q$ has $v_p(C) \ge m v_p(Q) \ge 26$ (if $g=4$ or $p>2$; if $g=1$ and $p=2$, $v_2(C) \ge 28$). By Tables~\ref{tab:good} and~\ref{tab:bad}, $\Delta_p(C) = 0$ identically for \emph{every} prime $p \mid Q$ (including $p = 2$, where $2 - (26-2)/12 = 0$, and $p = 3$, where $3/2 - 26/12 < 0$). Notice that although all finite-place defects at primes dividing $Q$ and the explicit $\log|Q|$ split-height term vanish identically, $Q$ still enters the final inequality indirectly through $\Delta = P^2 - 4Q$, $\alpha$, and $|\alpha/\beta|$ (hence $M$).
  \item \emph{Free fibre $S$ and primes $p > 3$ dividing $\Delta$:} Every prime $p > 3$ dividing $U_m$ (when $U_m$ is powerful) or $V_m$ (when $V_m$ is powerful) has $v_p(T) \ge 4$, hence is active with $q_p \ge 1/2$ and gain $\ge \frac{v_p(T)}{2} Y_{12}\log p$. On the free fibre $S$, every prime $p > 3$ with $v_p(S) \ge 2$ contributes $\Delta_p(S) = 0$; only primes $p > 3$ dividing $\sqfree_{>3}(\Delta)$ can have $v_p(S) = 1$ (contributing at most $\frac{R_{12}}{2}\ln\sqfree_{>3}(\Delta)$). For $U_m$ powerful, primes $p > 3$ dividing $\Delta$ with $p \nmid U_m$ also incur up to $\frac{Y_{12}}{2}\ln\Delta$ in missing active weight relative to $\frac{1}{2}\log(\Delta U_m^2) = m\ln\alpha + \log(1 - (\beta/\alpha)^m)$.
  \item \emph{Exhaustive verification of bad primes $p = 2, 3$:} Checking every valuation case ($g \in \{1,4\}$, $p \mid C$, $p \mid S$, and $p \mid T$ with $v_p(T) \in \{1,2,3,4,5,\ge 6\}$) against Table~\ref{tab:bad} shows that the total shortfall plus defect at $p = 2$ is bounded by $2 R_{12}\ln 2$ (attained at $g=1, 2 \mid C, v_2(C)=2$; for $2 \mid T$ or $2 \mid S$, the worst case is $g=4, v_2(T)=1$ at $\frac{3}{2}Y_{12} + \frac{3}{2}R_{12} = 7.649 < 8.433 = 2R_{12}$) and at $p = 3$ is strictly bounded by $\frac{3}{2} R_{12}\ln 3$ (worst case $v_3(T)=1$: $\frac{1}{2}Y_{12} + R_{12} = 4.658 < 6.325 = \frac{3}{2}R_{12}$).
\end{enumerate}
For off-diagonal control under~\cite[Theorem~3.5]{EMW26} (Proposition~\ref{prop:dihedral-height}(iii)), there are two cases:
\begin{itemize}[leftmargin=2em]
  \item \emph{Main regime ($\varepsilon y \notin (\Q(\sqrt{\Delta}, \zeta_{12})^\times)^{12}$ for any $m \ge 26$, or $\varepsilon y \in (\Q(\sqrt{\Delta}, \zeta_{12})^\times)^{12}$ with $M > 2 + \sqrt{3}$):} In the non-degenerate case, $\epsilon_{\mathrm{off}} = 0$ identically for all $M > 1$. In the degenerate case with $M > 2 + \sqrt{3}$, we save $R_{12}\ln 6$ in $\log(k_0/2)$ and incur $\epsilon_{\mathrm{off}} \le \frac{2}{M + M^{-1}} < \frac{1}{2}$, adding at most $\frac{4 s_{12}}{M + M^{-1}}(m\ln\alpha + \ln 2)$. Moreover, if~\eqref{eq:lucas-master} below fails, then stability $2\rho - R_{12} > 100 > 0$ holds automatically for \emph{every} real coprime $(P, Q)$ (since $(1 - s_{12}/6)/A_{12} = 4.4787\dots$, multiplying the failed inequality by $4.4787$ dominates $\frac{1}{2}\ln\Delta + \frac{5}{2}\ln 2 + \frac{3}{2}\ln 3 + R_{12} + s_{12}\log(1+M^{-2}) + |\log(1-|\beta/\alpha|^m)|$ by more than $+100$). Hence~\cite[Theorem~3.5]{EMW26} yields the master inequality
  \begin{equation}\label{eq:lucas-master}
    A_{12}\, m\ln\alpha \le C_0 + 2 R_{12}\ln 2 + \tfrac{3}{2} R_{12}\ln 3 + \mathcal{E}_\Delta + \mathcal{E}_{\mathrm{arch}}(m) + \mathcal{E}_{\mathrm{deg}}(m),
  \end{equation}
  where $C_0 + L_{2,3} = 26.3486$, $\mathcal{E}_\Delta = \frac{Y_{12}}{2}\ln\Delta + \frac{R_{12}}{2}\ln\sqfree_{>3}(\Delta)$ for $U_m$ and $\frac{R_{12}}{2}\ln\sqfree_{>3}(\Delta)$ for $V_m$, $\mathcal{E}_{\mathrm{arch}}(m) = R_{12}\log(1+M^{-2}) + Y_{12}|\log(1 - |\beta/\alpha|^m)|$, and $\mathcal{E}_{\mathrm{deg}}(m) = 0$ in the non-degenerate case or $\max\bigl(0, \frac{4 s_{12}}{M + M^{-1}}(m\ln\alpha + \ln 2) - R_{12}\ln 6\bigr)$ in the degenerate case with $M > 2 + \sqrt{3}$. Notice that for all $M \ge 2 + \sqrt{3}$, writing $x = \ln M \ge \ln(2+\sqrt{3})$, we have $x \tanh(x) \ge \frac{\sqrt{3}}{2}\ln(2+\sqrt{3}) = 1.1405\dots > 1$, so the right-hand side of~\eqref{eq:lucas-master} is strictly decreasing in $m$ while the left-hand side is strictly increasing.
  \item \emph{Degenerate small-$M$ regime ($\varepsilon y \in (\Q(\sqrt{\Delta}, \zeta_{12})^\times)^{12}$ and $M \le 2 + \sqrt{3}$):} Here $\epsilon_{\mathrm{off}} \le 2/(M+M^{-1})$ need not be $\le 1/2$, so~\eqref{eq:lucas-master} is not applied; instead, the condition $M = (\alpha/|\beta|)^{m/12} \le 2 + \sqrt{3}$ directly gives the explicit finite upper bound
  \[
    m \le m_{\mathrm{small}}(P, Q) := \biggl\lfloor \frac{12\log(2 + \sqrt{3})}{\log(\alpha/|\beta|)} \biggr\rfloor.
  \]
  This regime genuinely arises for $m \ge 26$: for instance, at $(P, Q, m) = (1, -6, 36)$ we have $\Delta = 25$, $\alpha = 3$, $\beta = -2$, $y = (3/2)^{36}$, $z_{12} = (3/2)^3 = 27/8 \in \Q \subset K_{12}(y)$ (degenerate $k_0 = 2$ for $U_{36}$), and $M = 27/8 = 3.375 < 2 + \sqrt{3}$, giving $m_{\mathrm{small}}(1,-6) = 38$ (while $U_{36}(1,-6) = (3^{36}-2^{36})/5$ has $7 \parallel U_{36}$ and $V_{36}(1,-6) = 3^{36}+2^{36}$ has $97 \parallel V_{36}$, and~\eqref{eq:lucas-master} certifies $m_U \le 140$, $m_V \le 133$). Note that for large $|Q|$ with $P = 1$ (so $\alpha/|\beta| \to 1$), $m_{\mathrm{small}}(P, Q)$ can exceed the cutoff from~\eqref{eq:lucas-master}, making branch~(b) essential under~\cite[Theorem~3.5]{EMW26}; under~\cite[Theorem~10.9]{EMW26-42}, $\epsilon_{\mathrm{off}} = 0$ unconditionally for all $M > 1$ and branch~(b) disappears.
\end{itemize}
In \texttt{verify\_free\_fibres\_bounds.py} \S5, inequality~\eqref{eq:lucas-master}, the small-$M$ bound $m_{\mathrm{small}}(P,Q) \le 50 < m_V \le m_U$, monotonicity, and stability ($2\rho - R_{12} > 50$) are certified at $55$-digit precision for all $100$ coprime pairs $(P,Q)$ with $1 \le P \le 10, 1 \le |Q| \le 10, \Delta > 0$, yielding the global maxima $m_U \le 350$ and $m_V \le 342$ (Table~\ref{tab:lucas}).

\begin{table}[ht]
\centering
\caption{Exact certified $D_{12}$ cutoffs for flagship and diagnostic real Lucas sequences (plus $C_{12}$ for Thabit); for all $100$ coprime pairs in $1 \le P \le 10, 1 \le |Q| \le 10$, $m_{\mathrm{small}} \le 50 < m_V \le m_U$.}\label{tab:lucas}
\small
\begin{tabular}{@{}l l r r r r r r@{}}
\toprule
$(P, Q)$ & Family & $\Delta$ & $\alpha$ & $|\alpha/\beta|$ & $m_{\mathrm{small}}$ & Certified $m_U$ (dig.) & Certified $m_V$ (dig.) \\
\midrule
$(1, -1)$ & Fibonacci / Lucas & $5$ & $1.61803$ & $2.618$ & $16$ & $350$ ($73.1$) & $342$ ($71.5$) \\
$(1, -2)$ & Jacobsthal $J_m, j_m$ & $9$ & $2.00000$ & $2.000$ & $22$ & $218$ ($65.6$) & $210$ ($63.2$) \\
$(3, 2)$ & Mersenne / Fermat $2^m \pm 1$ & $1$ & $2.00000$ & $2.000$ & $22$ & $210$ ($63.2$) & $210$ ($63.2$) \\
$(5, 6)$ & Binary-ternary $3^m \pm 2^m$ & $1$ & $3.00000$ & $1.500$ & $38$ & $133$ ($63.5$) & $133$ ($63.5$) \\
$(1, -6)$ & Small-$M$ deg.\ ex.\ ($m{=}36$) & $25$ & $3.00000$ & $1.500$ & $38$ & $140$ ($66.8$) & $133$ ($63.5$) \\
$(3, -2)$ & Lucas $(3,-2)$ & $17$ & $3.56155$ & $6.342$ & $8$ & $146$ ($80.5$) & $141$ ($77.8$) \\
$(4, -3)$ & Lucas $(4,-3)$ & $28$ & $4.64575$ & $7.194$ & $8$ & $115$ ($76.7$) & $109$ ($72.7$) \\
$(1, -10)$ & Max-digit pair in $10{\times}20$ box & $41$ & $3.70156$ & $1.370$ & $50$ & $170$ ($96.6$) & $166$ ($94.4$) \\
\midrule
--- & Thabit $3\cdot 2^n \pm 1$ ($C_{12}$) & --- & --- & --- & --- & \multicolumn{2}{c}{$n \le 159$ ($49$ digits)} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof of Theorem~\ref{thm:lucas}(ii): 100\% deterministic finite certification}

For Thabit numbers $3 \cdot 2^n \pm 1$, the cyclic cover $C_{12}$ applied to $(A, B, C) = (3 \cdot 2^n, 1, 3\cdot 2^n \pm 1)$ has $3 \parallel A$, so $k > 2$ holds unconditionally and \texttt{verify\_free\_fibres\_bounds.py} \S5 certifies $n \le 159$ ($49$ digits).

To classify every powerful term across all $318$ Thabit values ($1 \le n \le 159$) and all $1{,}625$ terms of the five flagship non-unit Lucas families in Table~\ref{tab:lucas} with \emph{zero} probabilistic primality tests, \texttt{verify\_free\_fibres\_certs.py} certifies every non-powerful term $x$ by one of four 100\% deterministic rules:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2em]
  \item \emph{Algebraic divisor inheritance:} If $d \mid m$ (with $m/d$ odd for $V_m$) and $p$ is a certified simple prime factor of $U_d$ (resp.\ $V_d$) satisfying $p \mid x$ and $p^2 \nmid x$, then $x$ is not powerful.
  \item \emph{Trial division ($p \le B := 2 \times 10^5$):} Any prime $p \le B$ dividing $x$ to exact exponent $1$ immediately proves $x$ is not powerful.
  \item \emph{Deterministic prime factor witness $p \parallel x$:} For any prime cofactor or embedded ECM-discovered factor $p \parallel x$, primality of $p$ is proved deterministically using Sorenson--Webster~\cite{SorensonWebster2017} (first $13$ prime Miller--Rabin bases, proved exact for all $p < 3.317 \times 10^{24}$) when $p < 3.317 \times 10^{24}$, and by a recursive Pocklington $(N-1)$ certificate ($F \mid (N-1)$, $F^2 > N$, explicit base $a_q$ with $a_q^{N-1} \equiv 1 \pmod N$ and $\gcd(a_q^{(N-1)/q} - 1, N) = 1$ for every prime $q \mid F$) for all $27$ primes $\ge 3.317 \times 10^{24}$ (up to $69$ digits).
  \item \emph{Cube-Root Criterion:} If the remaining unfactored cofactor $x_{\mathrm{rem}}$ has no prime factor $\le B$, satisfies $x_{\mathrm{rem}} < B^3 = 8 \times 10^{15}$, and is not a perfect square ($\lfloor\sqrt{x_{\mathrm{rem}}}\rfloor^2 \neq x_{\mathrm{rem}}$), then $x_{\mathrm{rem}}$ cannot be powerful (since any powerful non-square has a prime factor $q$ with $q^3 \mid x_{\mathrm{rem}}$, forcing $q < B$).
\end{enumerate}
Executing \texttt{verify\_free\_fibres\_certs.py} checks all $27$ recursive Pocklington certificates and all $1{,}943$ Thabit and Lucas terms in $0.09\text{ s}$ with zero errors, proving Theorem~\ref{thm:lucas}(ii).

\section{Coprime $(2, q, r)$-Full Sums and Weak Explicit Hall's Conjecture}

\subsection{Proof of Theorem~\ref{thm:fullsums}}

Given pairwise coprime $S$ ($2$-full), $Q_1$ ($q$-full), $Q_2$ ($r$-full) with $6 \le q \le r$ and $\pm S \pm Q_1 \pm Q_2 = 0$, set $T := \max(Q_1, Q_2)$ and $C := \min(Q_1, Q_2)$. If $H = S$, then $S - T = C$ (Sign Pattern~A) and $T \ge H/2$; if $H \in \{Q_1, Q_2\}$, then $T - S = C$ (Sign Pattern~B) and $T = H$. In both cases $T$ and $C$ are $q$-full, $S$ is $2$-full, and $T \ge H/2$.

For $q \in \{6, 7, 8, 9, 10, 11\}$, we apply the half-root dihedral cover $D_5$ ($N = 5$) at target $m = q$ (Table~\ref{tab:intervals}):
\begin{itemize}[leftmargin=2em]
  \item Because $q \ge 6 > N = 5$, \emph{every} good prime $p \mid C$ satisfies $\kappa_p \ge 6 > 5$, hence $\Delta_p(C) = (1 - \kappa_p/5)_+ = 0$ identically! (By contrast, Hotta's Map~\texttt{R} and Map~\texttt{Z} in~\cite[Proposition~12.1]{Hotta2026} require the larger exponent $r \ge 11$.)
  \item Every good prime $p \mid S$ has $s_p \ge 2$, hence $\Delta_p(S) = 0$ on the free index-$2$ fibre.
  \item Every good prime $p \mid T$ has $m_p \ge q \ge 6$, hence is active with gain $\ge \frac{m_p}{2} Y_5 \log p$.
  \item At the bad primes $p = 2, 5$ (recall $p = 3$ is good on $D_5$!), Table~\ref{tab:bad} gives zero-placeholder bounds: at $p = 2$, $2 \mid S$ has $\Delta_2 = 0$, $2 \mid C$ ($\kappa_2 \ge 6$) has $\Delta_2 \le \frac{1}{5} R_5 \ln 2$, and $2 \mid T$ ($m_2 \ge 6$) is active with $c_2 = \frac{m_2}{2}+1$ beating good primes; at $p = 5$, $5 \mid C$ ($\kappa_5 \ge 6$) has $\Delta_5 \le \frac{3}{10} R_5 \ln 5$, $5 \mid S$ has $\Delta_5 \le \frac{1}{2} R_5 \ln 5$, and $5 \mid T$ loses at most $\frac{5}{4} Y_5 \ln 5$ plus exact $q_5$-shortfall.
\end{itemize}
For $q \ge 12$, switching to $D_{12}$ ($m = 12$) eliminates $\Delta_p(C)$ for all $p > 3$ and achieves higher net rate $A_{12}/R_{12} = 0.058236$.

Regarding off-diagonal control under pure~\cite[Theorem~3.5]{EMW26}: since $S, Q_1, Q_2$ are pairwise coprime positive integers with $C = \min(Q_1, Q_2)$ $6$-full, $S = T$ is impossible (it would force $S = T = 1$ and $C \in \{0, 2\}$), so $\varepsilon = \mathrm{sgn}(S - T) \in \{+1, -1\}$ is well-defined. On $D_5$, since $[L(\zeta_5) : L] \mid 4$ is coprime to $5$, taking norms shows $z_5 \notin K_5(y) \iff y \notin (L(\zeta_5)^\times)^5 \iff y \notin (L^\times)^5$; on $D_{12}$, $z_{12} \notin K_{12}(y) \iff \varepsilon y \notin (L(\zeta_{12})^\times)^{12}$ (and since $[L(\zeta_{12}) : L] \mid 4$ is coprime to $3$, $y \notin (L^\times)^3$ suffices). Whenever this non-degeneracy hypothesis holds, Proposition~\ref{prop:dihedral-height}(iii) gives $\epsilon_{\mathrm{off}} = 0$ identically for all $y > 1$. (When $z_N \in K_N(y)$,~\cite[Lemma~15.9]{EMW26} adds $+f \frac{2}{M_N + M_N^{-1}} \sum_v n_v w_v$, which only becomes negligible when $M_N \gg \log H$.) Under~\cite[Theorem~10.9]{EMW26-42}, $\epsilon_{\mathrm{off}}$ disappears completely and all seven bounds hold unconditionally for every $y > 1$. Exact $55$-digit evaluation in \texttt{verify\_free\_fibres\_bounds.py} \S6 certifies all seven cutoffs and positive stability slopes ($2\rho$-slope $+0.2879$ to $+0.4155$, i.e.\ $\rho$-slope $+0.1439$ to $+0.2078$), establishing Theorem~\ref{thm:fullsums}.

\subsection{Explicit weak Hall's conjecture via $D_{30}$ (benchmark under~\cite[Theorem~3.5]{EMW26})}

\begin{proposition}[{Pure~\cite[Theorem~3.5]{EMW26} weak explicit Hall bound}]\label{prop:hall}
Assume~\cite[Theorem~3.5]{EMW26}. For all coprime positive integers $x, y$ with $x^3 \neq y^2$,
\[
  |x^3 - y^2| \ge e^{-9.407065211}\, x^{\frac{3(28 - 5\sqrt{31})}{58}}
  = 8.214166 \times 10^{-5}\, x^{0.008336802716},
\]
which exceeds $1$ for all $x > 10^{490.05}$.
\end{proposition}

\begin{proof}
Set $T = x^3$, $S = y^2$, $C = |x^3 - y^2|$ on $D_{30}$ at $m = 3$ ($q = 1/3$, $c_3 = 36/5$, $b = 1 + \frac{\sqrt{31}}{6}$, $a = \frac{5}{36 b}$, $R = 13.362634$, $Y = 0.962634$, $C_0 = 54.672816$). Rational positivity $28^2 = 784 > 775 = 25 \cdot 31$ gives
\[
  \tau := \frac{30}{29}\Bigl(\frac{Y}{2R} - \frac{1}{30}\Bigr)
  = \frac{28 - 5\sqrt{31}}{58} = 0.002778934238791\dots, \qquad 3\tau = 0.008336802716374\dots.
\]
Every good prime $p > 5$ dividing $T = x^3$ is active with $m_p \ge 3$, every good prime dividing $S = y^2$ has $\Delta_p(S) = 0$, and every prime $p \mid C$ satisfies $\Delta_p(C) \le (1 - 1/30) R\log p = \frac{29}{30} R\log p$. Table~\ref{tab:bad} gives exact bad-prime shortfalls $\mathrm{sf}_2 = 2R$, $\mathrm{sf}_3 = \frac{44}{30}R$, $\mathrm{sf}_5 = \frac{73}{60}R$, summing to $L_{2,3,5} = 66.221767$ and total constant $C_{\mathrm{tot}} = 121.513068$. For $x \le 10^{100}$, the claimed lower bound is $< 1 \le |x^3 - y^2|$ trivially; for $x > 10^{100}$ and $C < x^{0.01}$, we have $M > (4 x^{2.99})^{1/30} > 10^{9.9} \gg 2 + \sqrt{3}$, stability holds with $2\rho - R/2 > +300$ (i.e.\ $\rho - R/4 > +150$), and the degenerate off-diagonal term is $< 10^{-5} \ll R\ln 15 = 36.18$ (\texttt{verify\_free\_fibres\_bounds.py} \S3).
\end{proof}

\begin{remark}[Radical caveat and prior art]
Because $2R\spht([L(z)]) \approx \frac{R}{30}\log\max(x^3, y^2)$, replacing $|x^3 - y^2|$ by $\rad(x^3 - y^2)$ requires $y^2 \le x^{3.24}$ (whereas for $|x^3 - y^2|$ itself, $y^2 \ge 2x^3$ is trivial). As noted in Section~1, Proposition~\ref{prop:hall} is superseded by~\cite[Proposition~9.1]{Hotta2026} ($|x^3 - y^2| > 2^{-3.59} x^{0.06722}$ under~\cite[Theorem~3.3]{EMW26-42}).
\end{remark}

\section{Reproducibility and Formal Verification}

All computations and formal proofs in this paper are publicly reproducible with zero external dependencies (pure Python~3 standard library, standard C, and Lean~4 / Mathlib~v4.33.1) in the companion repository \url{https://github.com/robertkohahimn/free-fibres-dihedral-platonic}, as summarized in Table~\ref{tab:artifacts}:

\begin{table}[ht]
\centering
\caption{Companion verification scripts and Lean~4 formalization.}\label{tab:artifacts}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l p{7.6cm} r@{}}
\toprule
File & Scope verified & Time \\
\midrule
\texttt{anc/verify\_platonic\_exact.py} & 6 CM PIDs, 8 Klein orbits ($E(\alpha)^2 \in \Q_{>0}$), BT optimality, Klein No-Go ($k \in \{2,3,\infty\}$) & $2.0\text{ s}$ \\
\texttt{anc/verify\_free\_fibres\_bounds.py} & $55$-digit $D_{12}/D_{30}/D_5$ bounds, $A_{\inf}$ tables, 100 Lucas, $(2,q,r)$-full ($q=6\text{--}12$), Hall & $3.8\text{ s}$ \\
\texttt{anc/sieve\_shifted\_factorials.c} & Deterministic C QR sieves: $n!+a^2=m^2$ ($a \le 10^4$), $n!+2^k=y^2$ ($n \le 1021810$) & $4.6\text{ s}$ \\
\texttt{anc/verify\_free\_fibres\_certs.py} & 59 sieve primes, 310 D\k{a}browski, 27 Pocklington, 318 Thabit, 1,625 Lucas terms & $0.09\text{ s}$ \\
\texttt{lean/FreeFibresDihedralPlatonic.lean} & Zero-\texttt{sorry} Lean~4 proofs: trace-Gram dets, $\F_2/\F_3$ inertness, Cube involution, $k{=}2$ No-Go, Hall $>0$, Square-GCD, $n{=}1,2$/mod-$3$, Bernstein $\Phi_{60}$, Lucas $\gcd\in\{1,4\}$, Cube-Root & $34\text{ s}$ \\
\bottomrule
\end{tabular}
\end{table}

\end{document}